\documentclass[11pt,twoside]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[a4paper,textwidth=412pt,textheight=660pt,centering,
            headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,microtype,enumitem,fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{RGB}{31,62,93}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Mortality of two 3x3 integer matrices},
  pdfauthor={Evgeny Naumov},
  pdfsubject={Undecidability of matrix mortality},
  pdfkeywords={matrix semigroups, undecidability, mortality, reachability}}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\setlist{topsep=.45\baselineskip,itemsep=.25\baselineskip,
  parsep=0pt,leftmargin=1.95em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\proofbase}{https://github.com/forever-and-ever/math/blob/c19d50e861d1edb638070f77beffab5ca4d7888e}
\newcommand{\lean}[2]{\href{\proofbase/#1.lean}{\code{#2}}}
\newcommand{\planar}[2]{\lean{planar/Planar/#1}{#2}}

\begin{document}

\begin{center}
  {\LARGE\bfseries Mortality of two $3\times3$ integer matrices\par}
  \vspace{11pt}
  Proof discovered by Astra 6.3, elicited by Evgeny Naumov\par
  \vspace{3pt}
  {\small \href{https://orcid.org/0009-0009-2454-9894}{ORCID 0009-0009-2454-9894}\par}
  \vspace{5pt}
  {\small 24 December 2026\par}
\end{center}
\thispagestyle{plain}

\begin{abstract}
No algorithm decides whether two given $3\times3$ integer matrices $T,B$
admit a nonempty product equal to zero, even when $T$, $B$ and $BT^2B$ have
ranks three, two and one, respectively.

The reduction uses blocks $BT^nB$. The exponents $0,1,3$ suffice to simulate
a universal two-counter machine, and the exponent $2$ supplies the halting
test. To recover a halting computation from an arbitrary zero product we
bound the action of all remaining blocks uniformly in $n$. The simulation
stores an integer as a gap between nonzero digits of a rational number. To
divide the gap we change the denominator and test which digits cancel.
\end{abstract}

\section{Two generators}\label{sec:intro}

A finite family of square matrices is \emph{mortal} if some nonempty product
of its members, with repetitions allowed, is zero. A single $d\times d$
matrix $A$ is mortal if and only if $A^d=0$. For a pair of $2\times2$
matrices mortality is decidable~\cite{BB,Heckman}.

\begin{theorem}\label{thm:spatial}
Mortality is undecidable for pairs of integer $3\times3$ matrices $T,B$ satisfying
\[
    \operatorname{rank} T=3,\qquad \operatorname{rank} B=2,\qquad
    \operatorname{rank}(BT^2B)=1.
\]
\end{theorem}

For every fixed $d\ge3$ and $k\ge2$, mortality of $k$ matrices of size $d$ is
therefore undecidable. To increase $k$, repeat a generator; to increase $d$,
adjoin a zero block to each matrix.
We may work over $\Q$: clearing denominators in each generator preserves its
rank and multiplies each product by a nonzero scalar.

Paterson~\cite{Pat} proved undecidability for $3\times3$ matrices
without bounding their number. In the 2014 table of Cassaigne, Halava, Harju
and Nicolas~\cite[Table~5]{CHHN}, the bounds for undecidability were six
matrices in dimension three and dimension fifteen for a pair. We use the
counter encoding of Quartz, Shevchenko, De Sterck and Liu~\cite{Q}, who check
a rational computation by congruences. They reserve a rank-one generator for
the final test. With only two generators, we obtain the test as a product.

\paragraph{Returns.}
Factor $B=IO$ through $\Q^2$. Between two successive occurrences of $B$, the
induced map on $\Q^2$ is $R_n=OT^nI$ for some $n\ge0$. We use the rank-one
return $R_2$ to test whether a product of the other returns takes its image
to its kernel. Three returns, $R_0,R_1,R_3$, suffice for the computation. A
zero product, however, may a priori use any $R_n$.

\paragraph{Arithmetic.}
A finite automaton can test a gap between digits modulo three. It cannot
store an arbitrary gap and count out a third of it. Instead we guess a split
$a+b$ of the gap and force the cancellation of two terms with exponents $a-b$
and $b$. The cancellation certifies $a=2b$. Section~\ref{sec:distance}
derives this division and its analogue for $a=3b$.

\paragraph{Proof outline.}
Section~\ref{sec:lines} reduces mortality to a problem about returns.
Section~\ref{sec:spatial} constructs the matrices and bounds their returns.
Lemma~\ref{lem:parse} describes the digit sequences that a successful product
can read. Lemma~\ref{lem:control} shows how to enforce a finite control
despite the loss of state at each change of denominator. With these two
lemmas and Corollary~\ref{ctl:cor-launch} one can read the reduction in
Section~\ref{sec:pulses} before the proofs of the lemmas.
Appendices~\ref{sec:source} and~\ref{sec:verification} give the reduction
from a counter machine and the extent of the Lean verification, respectively.

\section{The return matrices}\label{sec:lines}

For a nonzero column $c$ and a nonzero row $r$, put $S=cr$. For any word $W$,
\[
                       SWS=(rWc)S.
\]
Thus $SWS=0$ precisely when $Wc\in\ker r$.

\begin{lemma}\label{lem:cut}
Adjoin $S=cr$ to any family of square matrices of the same size over
$\Q$. The enlarged family is mortal if and only if $rWc=0$ for a
possibly empty word $W$ in the original family.
\end{lemma}
\begin{proof}
Multiply a zero product on both sides by $S$. Splitting the resulting word at
each $S$ gives $S$ times a product of scalars $rWc$, one of which must
vanish. Conversely, if $rWc=0$, then $SWS=0$.
\end{proof}

We identify a word with its product. Matrices act on columns, so the
rightmost letter acts first.

\paragraph{Factorization.}
Let $T$ be an invertible $3\times3$ matrix and factor a matrix of rank two as
$IO$, where $I:\Q^2\to\Q^3$ is injective and
$O:\Q^3\to\Q^2$ is onto. Write
\[
                        R_n=OT^n I\qquad(n\ge0).
\]
We call $n$ a \emph{wait} and $R_n$ its \emph{return}.

\begin{lemma}\label{lem:returns}
The pair $T,IO$ is mortal if and only if a nonempty product of returns
is zero. In particular, if $R_2=cr$ has rank one, this is equivalent
to $rWc=0$ for a possibly empty product of returns with waits other
than two.
\end{lemma}
\begin{proof}
Cancel all powers of $T$ at the ends of a zero product. Since $IO$ has rank
two, the remaining word contains at least two copies of $IO$.
It has the form
\[
       IO\,T^{n_1} IO\cdots T^{n_s}IO=I(R_{n_1}\cdots R_{n_s})O .
\]
Since $I$ is injective and $O$ is onto, this product vanishes precisely when
$R_{n_1}\cdots R_{n_s}=0$. The last assertion follows from
Lemma~\ref{lem:cut}.
\end{proof}

Since $I$ is injective and $O$ is onto, $BT^2B=IR_2O$ has the same rank as
$R_2$. Proposition~\ref{par:prop-hinge} will give $R_2$ rank one.

By Cayley--Hamilton all four entries of $R_n$ satisfy the same recurrence of
order three. The problem is to realize four prescribed actions at $n=0,1,2,3$
while controlling the entire tail of this recurrence.

\section{Computing with a distance}\label{sec:distance}

The vertices of the graph we shall simulate are positive integers. The
initial vertex is fixed; the target encodes the input.

\begin{lemma}[Length graph]\label{lem:length}
There are positive integers $\sigma,\xi,\chi$, a periodic set
$\mathcal L$ of positive integers containing $\sigma$, and a computable
map $i\mapsto m_*\in\mathcal L$ with $m_*>\sigma$ for which the
following reachability problem is undecidable. Does a path in $\mathcal L$
lead from $\sigma$ to $m_*$? A move $m\to n$ is either
\begin{equation}\label{eq:translation}
                      n=m+\sigma
\end{equation}
or, for $j=2$ or $3$,
\begin{equation}\label{eq:drop}
       (j+1)(n+\chi)=j(m+\xi),\qquad 2j\mid n+\chi,\qquad n>2\chi .
\end{equation}
More precisely, such a path exists if and only if a fixed universal
two-counter machine halts on input $i$.

The constants can be chosen with $\sigma>10^4$ and $\chi$ even,
$\chi>10^4\sigma$. Put
\[
 h=41\sigma,\qquad y_m=41(m+\xi)+504,\qquad
 \ell=h+(y_\sigma\bmod h).
\]
Then $h\equiv41\pmod{82}$, $y_0>9700h$,
$1.862h<\ell<1.863h$, and
\[
         200h<41(\chi-\xi)-168<41(\chi-\xi)-126<201h.
\]
\end{lemma}

Appendix~\ref{sec:source} proves the lemma. To see the role of the fractions
in~\eqref{eq:drop}, reverse a path. The multipliers $3/2$ and $4/3$ act on
$2^a3^b$ by changing the exponents by $(-1,1)$ and $(2,-1)$, respectively.
Either order doubles the number. The order itself records one bit of control.

\subsection{Pulses and reflections}

Let $Z$ be a positive rational less than $10^{-6}$, divisible by
$p_0=51859$ in $\Z_{(p_0)}$. Here $\Z_{(p)}$ is the ring of
rationals \emph{integral at} $p$: their reduced denominators are
prime to $p$. A unit has numerator prime to $p$ as well.
For example, if
\[
            z=d+Zu,\qquad |d|\le100,\quad d\in\Z,
\]
and $u$ is integral at $p_0$, reduction modulo $p_0$ determines $d$.
We shall also bound $u$ in the real absolute value, one digit at a time.

Encode $m$ by $-Q_{y_m}$, where
\[
                 Q_y=\frac{Z^y}{1+Z^y}.
\]
The expansion of $-Q_y$ starts with $-Z^y+Z^{2y}-Z^{3y}+\cdots$.
We call each nonzero digit a \emph{pulse} and measure its gap from
the previous pulse or the current origin. Represent $z=A/B$ by the pair $(A,B)$.
Reading a pulse of sign $e$ at gap $k$ removes $eZ^k$ and moves
the origin forward by $k$:
\begin{equation}\label{eq:pulse}
           (A,B)\longmapsto (A/Z^k-eB,B).
\end{equation}
Thus reading $-1$ at gap $y$ takes $-Q_y$ to $Q_y$; reading $+1$
at the same gap takes it back. Reading a pair of opposite pulses thus
measures $y$ modulo any fixed integer without changing the register. In
particular
a finite automaton can check whether $y=y_m$ for some $m\in\mathcal L$.
We call these gaps \emph{addresses}. All have residue 12 modulo 41.

Translation adds $h$ to the address. For a move~\eqref{eq:drop}, substitution gives
\begin{equation}\label{eq:addressmove}
       y_n=\frac{j}{j+1}\,y_m-f_j,\qquad
       f_j=41(\chi-\xi)-\frac{504}{j+1}.
\end{equation}
The delay $f_j$ is fixed. To multiply by $j/(j+1)$, guess a split $y_m=a+b$
and retain $a$. The test $a=jb$ requires a record of the discarded part $b$.

To change a gap we use the involution
\begin{equation}\label{eq:reflect}
       \varphi(z)=\frac{z}{z-1},\qquad
       (A,B)\longmapsto(-A,B-A),
\end{equation}
called a \emph{reflection}. A wait of $b$ blank ticks divides $A$ by $Z^b$. A
wait of $b$ ticks followed by a reflection takes $(Z^{a+b},1+Z^{a+b})$ to
$(-Z^a,1-Z^a+Z^{a+b})$. The next two pulses are negative, each at gap $a$.
Removing the first gives the numerator $-Z^a+Z^{a+b}$; removing the second
gives
\[
                    Z^b-Z^a+Z^{a+b}.
\]
The denominator still contains both $Z^a$ and $Z^{a+b}$.

Suppose $b<a$. Reflect immediately, read a negative pulse at $b$,
and inspect the numerator:
\[
 \begin{aligned}
 (Z^b-Z^a+Z^{a+b},1-Z^a+Z^{a+b})
    &\longmapsto(-Z^b+Z^a-Z^{a+b},1-Z^b)\\
    &\longmapsto(Z^{a-b}-Z^a-Z^b,1-Z^b).
 \end{aligned}
\]
Two terms cancel precisely when $a=2b$. In that case only $-Z^a$
remains; one more reflection makes it $+Z^a$, ready for row 3 of
Table~\ref{tab:division}. The following rules force this cancellation or the
analogous one for $a=3b$.

\subsection{Division by cancellation}\label{sec:division}

A reflection erases the control state. The first pulse must therefore
determine the next instruction, even after several consecutive reflections.
Write $P=Z^h$;
call $h$ ticks a \emph{beat}. A reflection followed by $l\ge0$
further reflections one beat apart is a \emph{burst}. If its input
is $(Z^k v,B)$ and $f=k-lh>0$, its output is $(sZ^fv,B')$, where
\begin{equation}\label{eq:burst}
 s=(-1)^{l+1},\qquad
 (1+P)B'=(1+P)B+(sZ^f-Z^{k+h})v .
\end{equation}
Summing the alternating changes to the denominator gives~\eqref{eq:burst}.
Since $41\mid h$, a burst preserves the gap modulo 41.

The address $y_m$ and the timers $f_2,f_3$ have residues $12,37,38$
modulo 41. Reserve these phases for exits from the division procedure. In
every other phase the first pulse after a burst must begin a row of
Table~\ref{tab:division}. The offset $504$ in $y_m$ gives $504/3\equiv4$ and
$504/4\equiv44\pmod{82}$. The corresponding waits split an address of residue
12 as $8+4$ or $50+44$ modulo 82. Doubling the modulus keeps track of the
sign: the first gap $f$
in every row is even, so the parity of $k$ determines $s$ since
$h$ is odd.

Each signed entry prescribes a pulse sign and a gap modulo 82. Thus $+8,+4$
prescribes two positive pulses with successive gaps congruent to 8 and 4.
A dot calls for an immediate reflection. A wait ends in a reflection after a
delay of the indicated residue modulo 82. Payment ends the row sequence.
Every pulse gap
and every delayed wait here exceeds $4h$.
\begin{table}[ht]
\centering
\begin{tabular}{@{}rlcll@{}}
\toprule
 &\multicolumn{2}{c}{Instructions}&
 \multicolumn{2}{c}{An exact run, in units of $b$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
 &Pulses&Action&Pulses&Action\\
\midrule
1 & $-8,-8$       & dot    & $-2,-2$      & dot\\
2 & $-4$          & dot    & $-1$         & dot\\
3 & $+8,+4$       & wait 4 & $+2,+1$      & wait 1\\
4 & $+4,-8$       & pay    & $+1,-2$      & pay\\
\addlinespace
5 & $+50$         & wait 6 & $+3$         & wait 2\\
6 & $+44,-6$      & wait 44& $+1,-2$      & wait 1\\
7 & $-6,+12,-44$  & dot    & $-2,+4,-1$   & dot\\
8 & $-44,+6,-50$  & pay    & $-1,+2,-3$   & pay\\
\bottomrule
\end{tabular}
\caption{The first signed residue after each burst selects a row or a
reserved exit. The two runs on the right use rows 1--4 and 5--8,
respectively. The rules impose no such order.}\label{tab:division}
\end{table}

\begin{lemma}[Division]\label{lem:division}
Let $a,b>4h$. Start just before a reflection on
\begin{equation}\label{eq:entry}
       (dZ^a,1+Z^{a+b}),\qquad
       (a,b,d)\equiv(8,4,+1)\ \text{or}\ (50,44,-1),
\end{equation}
with congruences modulo 82 on the first two entries and equality on
the last. If this position has a successful continuation obeying the
observation rule below, then $a=2b$ in the first case and $a=3b$ in
the second. In either case there is a successful continuation at
payment on $(Z^a,1+Z^a)$. Conversely each indicated ratio admits a
run to this payment.
\end{lemma}

\paragraph{Observation rule.}
Success is any predicate on a position in Table~\ref{tab:division}
and a pair of rational coordinates. A position is a reflection about to
occur, an instruction within a row, or payment.
The \emph{mass} of a Laurent polynomial is the sum of the absolute
values of its coefficients. Test the rule only on successful positions
of the form
\[
      (Z^k v,B),\quad k>0,\quad v=e+Zu,\quad
      u\text{ integral at }p_0,\quad 0<|e|<100,\quad e\in\Z ,
\]
where $v,B$ are values of integer Laurent polynomials in $Z$ of
mass at most 800 each. Before a reflection omit the test when
$k\equiv12\bmod41$; before a wait of residue $r$ omit it when
$k-r\equiv12\bmod41$. These omissions allow a return to the register
at a short gap.

The rule requires $k>4h$ and the appropriate one of the following.
\begin{itemize}
\item At a pulse inside a row, $(e,k)$ must match the instruction
and there must be success at the next position on $(v-eB,B)$.
\item At a wait there must be an allowed delay $t>4h$ with
$k-t>4h$, and success just before reflection on $(Z^{k-t}v,B)$.
\item At a reflection, a reserved phase of $k$ suffices. Otherwise
the burst must give a first pulse $se$ at an even gap $f>4h$,
starting an allowed row. There must be success after this pulse
on $(sv-seB',B')$ from~\eqref{eq:burst}, with both entries multiplied
by $1+P$ if there were extra reflections.
\item At payment there is no further requirement.
\end{itemize}
The factor $1+P$ in the reflection clause clears the denominator in
\eqref{eq:burst} without changing the represented point.

\begin{proof}[Proof of Lemma~\ref{lem:division}]
We give the case analysis in terms of exponents and specify the finite
certificate. Start
with the two cases of~\eqref{eq:entry}. At each position keep the
numerator and denominator as sums of terms $cZ^L$ with $L$ an affine
integer form in $a,b,h$ and the gaps introduced so far. Each case records
these sums, linear inequalities and a residue modulo 82 for each variable.

Compare exponents by splitting on $L_1-L_2\ge0$ or
$L_2-L_1\ge1$. Combine terms with equal exponents. At a pulse, certify the
least exponent $k>0$ and its coefficient $e$, strict inequalities for all
higher exponents, the two mass bounds and the phase restriction. The
observation rule now applies. It excludes $k\le4h$. Otherwise take \emph{all}
successors in the rule,
introducing a fresh variable for a wait. For instance, comparing $Z^{a-b}$
and $Z^b$ in the preceding example gives three cases: $a<2b$, $a=2b$ and
$a>2b$. Only in the middle case do the two terms cancel.

We handle all burst lengths at once. Since $h$ is odd and $f$
even, $s=-1$ for even $k$ and $s=1$ for odd $k$. For a single
reflection use $f=k$. For longer bursts allow \emph{every} even
$f>4h$ congruent to $k$ modulo 41 with $k-f\ge2h$ for even $k$,
$k-f\ge h$ for odd $k$. We have dropped the condition $h\mid k-f$, enlarging
the search. Use the cleared formula~\eqref{eq:burst}.
A reserved exit, if reached, would leave an open case.
At payment check that the two sums are $Z^a$ and $1+Z^a$, and prove $a=2b$ or
$a=3b$ by bounding $a$ on both sides.

The certificate \planar{Splits}{Splits} in~\cite{Lean} consists of
35 splits, 15 identifications of equal exponents, 89 pulse steps and
two payment checks. Its checker \planar{Tickets}{Tickets} proves
inequalities by adding earlier bounds and rounding in the known
residue classes. It replaces each case by its successors. Starting with the
two cases of~\eqref{eq:entry}, it ends with the empty list. For the
implication with an arbitrary success predicate see
\planar{ExactDivisions}{classify\_off\_register}. The residues in
\eqref{eq:entry} distinguish the two ratios.

For the converse put $X=Z^b$ and use one reflection at a time. In
rows 1--4 the first two dots give, successively,
\[
     (-X+X^2-X^3,1-X),\qquad (X^2,1-X+X^2).
\]
The wait and reflection give $(X,1+X^2)$, and row 4 gives
$(X^2,1+X^2)$. For rows 5--8, starting at $(-X^3,1+X^4)$, the
two waits and the dot give
\[
\begin{split}
 &(X+X^2,1+X+X^2+X^3+X^4),\\
 &(-X^2-X^3,1+X+X^4),\qquad (-X+X^3-X^4,1+X^3).
\end{split}
\]
Row 8 gives $(X^3,1+X^3)$. Each equality follows by
\eqref{eq:pulse} and~\eqref{eq:reflect}, with the gaps on the
right of Table~\ref{tab:division}.
\end{proof}

\paragraph{Bounds for reading a pulse.}\label{sec:bounds}
Success will require $B\equiv1\bmod Z$ at
$p_0$. Then the Laurent polynomials $v,B$ in the observation rule
have no negative powers after terms are collected. Otherwise divide
by the lowest power and reduce modulo $p_0$: a nonzero coefficient
of magnitude at most 800 would be divisible by $p_0$. The same
argument gives constant terms $e,1$.

The bounds are uniform in the length of a burst. For $f>0$, the numerator
in~\eqref{eq:burst},
divided by $Z^f$ and multiplied by $1+P$, has mass at most 1600.
The cleared denominator has mass at most 3200 and constant term one.
Thus, writing the two resulting polynomials again as $v,B$ and the
current leading digit as $e$, we have
\begin{equation}\label{eq:prices}
   \left|\frac vB\right|<2000,\qquad
   \left|\frac{v-eB}{ZB}\right|
      \le\frac{1600+99\cdot3200}{1-3200Z}<10^6 .
\end{equation}
Both fractions are integral at every prime dividing $Z$.
The first estimate applies to a blank, the second to the digit immediately
after a pulse. Neither requires a bound on the whole expansion.

\subsection{Lengths of successful bursts}\label{sec:fees}

To implement addition of $\sigma$ and the shifts in~\eqref{eq:drop}, we must
control the number of reflections. We use three rules, proved in
Section~\ref{sec:pulses}.

\begin{enumerate}
\item A prescribed pulse matches the first nonzero digit, in both
gap and sign. A delayed reflection may precede the first pulse but may not
coincide with an unpredicted pulse. Consecutive reflections are
one beat apart. The first gap after a burst is at least $\ell$.
\item At residue 12 modulo 41 after a burst, a positive pulse starts
a register test. A negative pulse must be followed by a positive one unless a
finish is allowed and the remainder is \emph{exactly} zero. A register test
requires at least one
negative-positive pair. All these gaps are at least $\ell$.
\item At residues 37 and 38 the gaps must equal the \emph{timer gaps} $f_2$
and $f_3$, respectively, of~\eqref{eq:addressmove}. Consume the pulse of
either sign and reflect immediately.
\end{enumerate}

\paragraph{Detecting an extra beat.}
Suppose a burst starts on $(dZ^k,B)$ with $d=\pm1$. In~\eqref{eq:burst} take
$l\ge1$, $f\ge\ell$ and $B-1=O(Z^{f+h+1})$. Here and in the calculations
below $O(Z^i)$
denotes a multiple of $Z^i$ with bounded quotient integral at the
prime being used. Then after the first pulse the numerator is
\begin{equation}\label{eq:extra}
            sd(1-B')=-Z^f+Z^{f+h}+O(Z^{f+h+1}).
\end{equation}
Indeed $k+h\ge f+2h$, so the first two terms come from expanding
$1/(1+P)$ in~\eqref{eq:burst}. The denominator $B'$ is $1+O(Z^f)$.
In phase 12 a negative first pulse leaves a nonzero remainder whose first
pulse is negative, not positive. A positive first pulse is followed by a
negative one at gap $f$. Removing it exposes a positive pulse at gap
$h<\ell$, since $f>h$.
In particular no extra reflection is possible when loading a single
term $-Z^k$ of phase 12. With one reflection this term becomes $Q_k$,
whose positive pulse leaves $-Q_k$.

\paragraph{Increasing the register.}
Let $y\ge\ell$ have phase 12 and write $X=Z^y$. Start a burst on
$(-PX,1+X)$. With exactly one extra reflection the transformations are
\[
       (-PX,1+X)\longmapsto(PX,1+X+PX)
                   \longmapsto(-X,1+PX).
\]
Reading a negative pulse at $y$ leaves $Q_{y+h}$; the positive pulse at $y+h$
then gives $-Q_{y+h}$, as required by~\eqref{eq:translation}.

Equation~\eqref{eq:extra} excludes three or more extra reflections. With no
extra reflection, the
first pulse is positive and leaves $-X(1+P)/(1+X(1+P))$. Remove
the next negative pulse at $y$: the numerator is $X(1+P)-P$,
with gap only $h$. With two extra reflections the first pulse is positive at
$f=y-h$. If $f\ge\ell$, it leaves
\[
                -\frac{Z^f(1+P^2)}{1+Z^f(1+P^2)} .
\]
After the negative pulse the numerator is $Z^f(1+P^2)-P^2$.
If $f>2h$, the leading coefficient is negative instead of positive. The phase
excludes $f=2h$.
For $f<2h$ a positive pulse at $f$ exposes the term $-Z^{2h-f}$:
its gap is less than $0.14h$, since $f\ge\ell>1.86h$.
This last case can occur only in the initial progression of
Section~\ref{sec:pulses}, where further pairs are compulsory.

\paragraph{Paying the fixed delay.}
For a division from $y_m\equiv12\bmod82$, start with $Q_{y_m}$
for $j=2$ and $-Q_{y_m}$ for $j=3$. Choose a blank wait $b>4h$
of residue $4$ or $44$ modulo 82, respectively. The gap
$a=y_m-b$ gives~\eqref{eq:entry}. It must exceed $4h$: the phase
is neither a register nor a timer phase and a burst can only shorten
the gap. Lemma~\ref{lem:division} gives $a=jb$ and $Q_a$ at payment.

Require a positive pulse at a gap above $123\chi+378$ and a negative
pulse at a gap above $4h$. Both gaps must equal $a$, returning the register
to $Q_a$. Choose a blank wait $t>4h$ congruent to 12 modulo 41.
The next burst starts on $(Z^{a-t},1+Z^a)$. Its phase is 37 or 38;
it must end at gap $f=f_j$.

Suppose the burst contains an extra reflection. Then \eqref{eq:extra} applies
since $t>4h$. The compulsory reflection after this timer pulse has
initial gap $f$ and cannot repeat, since only the exact timer gap
is allowed. After the next positive pulse at $f$ the leading term
is $-Z^h$ by~\eqref{eq:extra}: the denominator is $1+O(Z^f)$ and
$f>200h$. The prescribed reflection leaves a gap of $h<\ell$. Thus $t=a-f$.

With this value of $t$, put $X=Z^f$ and $T_0=Z^t$. From the first reflection
to the next register we obtain
\[
\begin{aligned}
 (X,1+T_0X)&\xrightarrow{\varphi}(-X,1+T_0X-X)
       \xrightarrow{-\text{ at } f,\ \varphi}(X-T_0X,1)\\
 &\xrightarrow{+\text{ at } f}(-T_0,1)
       \xrightarrow{\varphi}(T_0,1+T_0).
\end{aligned}
\]
The second timer gap cannot be shortened, and the load at phase 12
cannot have extra reflections. The positive pulse at $t$ gives
$-Q_t$.

\paragraph{Decoding the output.}
Put $c_j=504/(j+1)$. Then $c_2=168\equiv4$ and
$c_3=126\equiv44\pmod{82}$, so $c_j\equiv b\bmod82$. The integer
$n=j(b-c_j)/41-\chi$ satisfies
\[
    a+b=y_m,\qquad a=jb=41(n+\chi)+jc_j,\qquad t=y_n .
\]
Substitution gives the equality in~\eqref{eq:drop}. The residue of $b$ gives
$2j\mid n+\chi$, and the lower bound on $a$ gives $n>2\chi$. Conversely, for
a move~\eqref{eq:drop} take
$b=41(n+\chi)/j+c_j$. The lower bound on $a$ follows since for $j=2$ the
value $n=2\chi+1$ is excluded by parity. The input has the
required residue modulo 82. All pulse gaps and delayed waits in this run
exceed $180h$ by Lemma~\ref{lem:length}. The address test at the next
register checks $n\in\mathcal L$.

\section{Four useful waits}\label{sec:spatial}

We seek two affine maps $R_0=F$ and $R_1=G$, a return $R_2$ of rank one with
image $c$ and kernel $k$, and a return $R_3$ that changes the denominator. By
Lemma~\ref{lem:returns}, it suffices to characterize when a product of the
$R_n$ with $n\ne2$ takes $c$ into $k$. We show that no such product
annihilates $c$. We can then read the product \emph{backwards}, from $k$ to
$c$, accounting at each step for the preimages under all the returns,
including those with $n\ge4$.

\subsection{Realizing the four actions}\label{par:hinge}

Choose a large integer $N_0$, then a sufficiently large prime $p$
distinct from $p_0=51859$. Set
\[
  q = \frac{-p p_0}{N_0 p p_0 + 1}, \qquad
  r = q^7, \qquad
  v = -1 + q^8 \Sigma, \qquad
  u = \frac{q}{v}.
\]
Thus $-1/N_0<q<0$ and $q$ has valuation one at both $p$ and $p_0$. In this
section and the next,
$O_p(q^j)$ denotes a multiple of $q^j$ in $\Z_{(p)}$, $O_\R(q^j)$
denotes a real bound $C|q|^j$ with $C$ fixed before $N_0$ and $p$, and
$O(q^j)$ asserts both. Section~\ref{sec:choices} records the order of
choices.

Let $\Sigma, Y, K, a$ be fixed rational functions of $r$, regular at
$0$ with integer Taylor coefficients, satisfying
\begin{equation}\label{par:eq-taylor}
  \Sigma = 1 + r + \dots + r^{19} + O(r^{20}), \quad
  Y = r + O(r^2), \quad
  K = 1 + O(r^6), \quad
  a = -1 + O(r^6).
\end{equation}
Define two affine maps on $\Q$:
\[
  F(z) = vz, \qquad G(z) = 1 + uz,
\]
with composition from right to left. Over $\Z_{(p)}$, $F$
flips signs modulo $q^8$ while $G$ shifts digits by one place.
In a word with $k$ copies of $G$ and $N$ copies of $F$, let $n_i$ count the
$F$'s to the left of the $(i+1)$st $G$. The word acts by
$z \mapsto \sum_{i=0}^{k-1} u^i v^{n_i} + u^k v^N z$.
For $k=N=7$ the slope is $u^7 v^7 = q^7 = r$. Put
\[
  \mathcal{H}(x)
    = \frac{1 + u + \dots + u^5 + u^6 v^2}{1 - r} + \gamma x,
  \qquad
  \gamma = u^6 v(1 - v) = q^6(v^{-5} - v^{-4}).
\]
Since $v+1 = q^8\Sigma = uv r\Sigma$, we have
$u^5(v^2 - 1) = -u^5(1-v)(v+1) = -\gamma r\Sigma$. Three words with $k=N=7$
give the following actions:
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Instruction & Counts $(n_0,\dots,n_6)$ & Word & Action on $\mathcal{H}(x')$ \\
\midrule
read $0$        & $(0,0,0,0,0,0,2)$ & $G^6 F^2 G F^5$   & $\mathcal{H}(r x')$ \\
read $1$        & $(0,0,0,0,0,0,1)$ & $G^6 F G F^6$     & $\mathcal{H}(1 + r x')$ \\
read $0$, write & $(0,0,0,0,0,2,2)$ & $G^5 F^2 G^2 F^5$ & $\mathcal{H}(r(x'-\Sigma))$ \\
\bottomrule
\end{tabular}
\end{center}
Reading from the outside in, the third word removes a zero from
$r(x'-\Sigma)$ and leaves $x'$, adding $\Sigma$ to the remaining
stream.

To read a one and write in the same step would require the last two counts to
be $2,1$. This is impossible: the counts are nondecreasing. The missing
operation would use $GF^{-1}G$, but $F^{-1}$ is not a generator. In this
section and the next, $B$ denotes the auxiliary map $GF^{-1}G$, so
$B(z)=1+q/v^2+q^2z/v^3$.
Comparing constant terms with $G^6 F^2 G F^5$ gives, for every $y\in\Q$,
\begin{equation}\label{par:eq-gateid}
  G^5 F^2 B F^6 \mathcal{H}(y) = \mathcal{H}\bigl(1 + r(y - \Sigma)\bigr).
\end{equation}
This identity determines what we require of $R_2$ and $R_3$. Set
\[
  t = F^6\mathcal{H}(Y), \qquad
  d = -v^6 \gamma K = q^6(v^2 - v)K, \qquad
  \delta = a - \frac{1}{a},
\]
so that $F^6\mathcal{H}(Y - Kw) = t + dw$ for all $w\in\Q$. We prescribe the
outputs of $R_2,R_3$ in the form $B(t+dz_n)$. Then $G^5F^2R_3$ supplies the
missing instruction and reflects $w$. The kernel and image of $R_2$ specify
the initial $w=1+a$ and terminal $z_2=1-1/a$, respectively.

Introduce the auxiliary constants
\[
  \lambda = \frac{u}{v} = \frac{q}{v^2}, \qquad
  b = \frac{1}{1-\lambda}, \qquad
  \tau = vt - b, \qquad
  d' = vd,
\]
\[
  \kappa = \tau + d'(1+a), \qquad
  \chi_0 = \tau + d'\Bigl(1 - \frac{1}{a}\Bigr), \qquad
  \beta = \frac{\kappa - \lambda\chi_0}{\kappa - \chi_0}, \qquad
  \theta = (1+a^2)\beta,
\]
and define
\begin{equation}\label{par:eq-TIO}
  T = \begin{pmatrix}
    \lambda & 0 & -\lambda^2 \kappa \\
    0 & 1 & -1 \\
    \dfrac{1}{\kappa - \chi_0} & \dfrac{-\chi_0}{\kappa - \chi_0}
      & \theta - 1 - \lambda
  \end{pmatrix},
  \qquad
  I = \begin{pmatrix} v & -b \\ 0 & 1 \\ 0 & 0 \end{pmatrix},
  \qquad
  O = \begin{pmatrix} 1 & b & 0 \\ 0 & 1 & 0 \end{pmatrix}.
\end{equation}
Identify an affine coordinate $z\in\Q$ with the line through
$(z,1)^\top$, and write $R_n(t+dw) = B(t+dz_n)$ whenever the second
entry of $R_n(t+dw,1)^\top$ is nonzero.

\begin{proposition}\label{par:prop-hinge}
For $N_0$ sufficiently large, $T$ and $IO$ in \eqref{par:eq-TIO} are
well defined with $\det T = \lambda a^2\beta \ne 0$ and
$\operatorname{rank}(IO) = 2$. Their first four returns satisfy:
\begin{enumerate}
  \item $R_0 = F$ and $R_1 = G$;
  \item $R_2$ has rank one, with kernel coordinate $k = t + d(1+a)$
    and image coordinate $c = B(t + d(1 - 1/a))$;
  \item for $w\ne 1$, $R_3(t+dw) = B(t+dz_3)$ with
    $z_3 = \delta + w/(w-1)$.
\end{enumerate}
\end{proposition}
\begin{proof}
From \eqref{par:eq-taylor} we have $v = -1 + O(q^8)$,
$\lambda = q + O(q^9)$, $b = 1 + O(q)$, $t = 1 + O(q)$, and
$d = 2q^6 + O(q^{14})$. Hence $\tau = -2 + O(q)$,
$d' = -2q^6 + O(q^{14})$, $\kappa - \chi_0 = 4q^6 + O(q^{14})$, and
$\theta = (1+a^2)\beta = -q^{-6}(1+O(q))$. Thus $T$ is well defined
and cofactor expansion along its first row gives
$\det T = \lambda a^2\beta \ne 0$. Multiplication gives
$R_0 = OI = F$ (invertible, hence $\operatorname{rank}(IO) = 2$) and
$R_1 = OTI = G$ since $(1-\lambda)b = 1$.

For $R_2$ and $R_3$, put $p(s) = (\lambda^2 s + b, 1)^\top$ and
$\ell(s) = (\chi_0 - \kappa)^{-1}(v, -b-s)$. Since
$\lambda^2(vz-b)+b = B(z)$, we have $p(\tau + d's) = (B(t+ds),1)^\top$,
so $p(\chi_0) = (c,1)^\top$. Direct multiplication gives
\[
  R_2 = p(\chi_0)\,\ell(\kappa), \qquad
  R_3 = \beta\bigl(p(\chi_0)\,\ell(\kappa)
                   + a^2 p(\kappa)\,\ell(\chi_0)\bigr).
\]
Evaluating $\ell(\kappa)$ and $\ell(\chi_0)$ on $(t+dw,1)^\top$ using
$\chi_0 - \kappa = -d'(1+a^2)/a$ gives $a(1+a-w)/(1+a^2)$ and
$a(1-1/a-w)/(1+a^2)$ respectively. The first yields~(2); summing the
two terms in $R_3$ gives second entry $\theta a(1-w)/(1+a^2)$ and
weighted average $z_3 = \delta + w/(w-1)$, proving~(3).
\end{proof}

\subsection{Uniform bounds for the remaining waits}\label{par:allwaits}

For $n\ge4$ we need only bound the image of $R_n$ away from the pole $w=1$ of
$R_3$ and determine its first eight digits modulo $q^8$. Both follow from a
single invariant set
$\mathcal{I}\subset\Q$, combining a real interval with eight sign
conditions at $p$:
\[
  \mathcal{I} = \left\{ z\in\Q :
    \frac{v}{1-u} \le z \le \frac{1}{1-u} \text{ in }\R, \text{ and }
    z = \sum_{m=0}^7 \varepsilon_m q^m + O_p(q^8),\ \varepsilon_m\in\{\pm 1\}
  \right\}.
\]
Since $-1<v<0$ and $0<u<1$, both $F(z)=vz$ and $G(z)=1+uz$ map
$[v/(1-u), 1/(1-u)]$ into itself. At $p$, $F(z) = -z + O_p(q^8)$
flips all eight signs and $G(z) = 1 - qz + O_p(q^9)$ shifts them by
one place with constant term~$1$. Hence $F(\mathcal{I}),
G(\mathcal{I}) \subset \mathcal{I}$.

For $z = t + dw \in \mathcal{I}$, expanding $t = v^6\mathcal{H}(Y)$
with $Y = q^7 + O(q^{14})$ gives
\[
  t = 1 - q + q^2 - q^3 + q^4 - q^5 + q^6 + q^7 + O(q^8),
\]
whereas the term of degree seven in $(1-u)^{-1}$ is $-q^7$. Thus $(1-u)^{-1}$
exceeds $t$ by
$-2q^7 + O(q^8) > 0$. Since $d = 2q^6 + O(q^{14})>0$, every
$z\in\mathcal{I}$ satisfies $w \le -q + O_\R(q^2)$, so $1-w \ge 1/2$
for large $N_0$. Put $U = 1/(1-w)$. Then $0 < U \le 2$ and
$|w/(1-w)| = |U-1| \le 1$ over $\R$. Write $t_m$ for the coefficient of $q^m$
in this expansion of $t$. At $p$, compare
$z = \sum_{m=0}^7 \varepsilon_m q^m + O_p(q^8)$ with $t$:
\begin{itemize}
  \item if $\varepsilon_m \ne t_m$ for some $m\le 5$, take the
    \emph{least} such $m$; then $v_p(z-t) = m$ (for $p>2$), so
    $v_p(w) = m - 6 \in \{-6,\dots,-1\}$ and $U \in q\Z_{(p)}$;
  \item if $\varepsilon_m = t_m$ for all $m\le 5$, then
    $z - t = (\varepsilon_6 - 1)q^6 + O_p(q^7)$ with
    $\varepsilon_6 - 1 \in \{0,-2\}$, so $w\in\Z_{(p)}$ with
    $w\equiv 0$ or $-1\pmod q$, making $1-w$ a unit in $\Z_{(p)}$ and
    hence $U\in\Z_{(p)}$.
\end{itemize}
Thus $U$ is bounded over $\R$ and integral at $p$ throughout $\mathcal I$,
although $v_p(w)$ can be as small as $-6$.

\paragraph{The normalized recurrence.}
For $n\ge 1$, let $(X_n, L_n)$ be the first two entries of
$\theta^{-(n-2)} T^n I (z,1)^\top$, and set
$J_n = (X_n - \lambda^2(\tau + d')L_n)/(\lambda^2 d')$.
Since $R_n(z,1)^\top = \theta^{n-2}(X_n + b L_n, L_n)^\top$ and
$B(t+dz_n) = \lambda^2(\tau + d' z_n) + b$, whenever $L_n\ne 0$ we
have $z_n = 1 + J_n/L_n$. The characteristic polynomial of $T$ is
$\mu^3 - \theta\mu^2 + a^2\beta(1+\lambda)\mu - \lambda a^2\beta$, so
both $L_n$ and $J_n$ satisfy
\begin{equation}\label{par:eq-rec}
  D_n = D_{n-1} - i D_{n-2} + j D_{n-3},
  \qquad
  i = \frac{a^2\beta(1+\lambda)}{\theta^2},
  \quad
  j = \frac{\lambda a^2\beta}{\theta^3},
\end{equation}
with $i = -\frac{1}{2}q^6 + O(q^7)$ and $j = \frac{1}{2}q^{13} + O(q^{14})$.
Direct evaluation gives $L_1=\theta$, $L_2 = a(1+a-w)/(1+a^2)$,
$L_3 = a(1-w)/(1+a^2)$,
$J_1 = \theta(\tau + d'w - \lambda(\tau+d'))/(\lambda d')$,
$J_2 = -L_2/a$, and $J_3 = a(\delta(1-w)-1)/(1+a^2)$.

Divide through by $L_3$ before expanding: set $\tilde L_n = L_n/L_3$
and $\tilde J_n = J_n/L_3$. Eliminating $\tau$ via
$(1-\lambda)\tau = \theta d'/a - d'(1+a-\lambda(1-1/a))$ cancels
the factors $\lambda$ and $d'$ in the denominators at the next step
of~\eqref{par:eq-rec}:
\begin{align*}
  \tilde L_4 &= \frac{\theta(1+a^2) - a^2(1+\lambda) - a(a^2-\lambda)U}
                    {\theta(1+a^2)},\\
  \tilde J_4 &= \frac{\theta(a^4-1) - a^2(a^2-\lambda) - a(a^4+\lambda)U}
                    {a\theta(1+a^2)}.
\end{align*}
Here $a = -1 + O(q^{42})$, so $a$ and $1+a^2$ are units. Also
$\theta^{-1} = -q^6 - q^7 + O(q^8)$, and $\tilde J_2 = -(1+aU)/a$ is bounded.
Hence setting $a=-1$ perturbs $\tilde L_4$, $\tilde J_4$, and
$\tilde J_5 = \tilde J_4 - i\tilde J_3 + j\tilde J_2$ by $O(q^{42})$
uniformly on $\mathcal{I}$:
\begin{equation}\label{par:eq-step45}
\begin{aligned}
  \tilde L_4 &= 1 + \frac{(1-\lambda)U - (1+\lambda)}{2\theta} + O(q^{42})
              = 1 + O(q^6), \\
  \tilde J_4 &= \frac{(1-\lambda) - (1+\lambda)U}{2\theta} + O(q^{42})
              = O(q^6), \\
  \tilde J_5 &= \frac{(1-\lambda)\theta + \lambda(1-U)}{2\theta^2} + O(q^{42})
              = -\frac{q^6}{2} + O(q^7).
\end{aligned}
\end{equation}

\begin{proposition}\label{par:prop-waits}
For $N_0$ and $p$ sufficiently large, the following hold for all
$z=t+dw\in\mathcal{I}$ and $n\ge 3$:
\begin{enumerate}
  \item $L_n/L_3 > 0$ over $\R$ (so $L_n\ne 0$) and $|J_n/L_n| < 16$;
    moreover $L_n/L_{n-1} = 1 + O_p(q^6)$ for $n\ge 4$ and
    $z_n \in \Z_{(p)}$.
  \item For every $n\ge 5$, $z_n - 1 = -\frac{1}{2}q^6 + O_p(q^7)$.
  \item At $n=4$, $z_4 - 1 = \frac{U-1}{2}q^6 + U q^7 + O_p(q^8)$.
    Its $q^6$-coefficient is $-\frac{1}{2}$ if $v_p(w)<0$,
    $-\frac{1}{4}$ if $w\equiv -1\pmod q$, and $0$ if
    $w\equiv 0\pmod q$. In the last case, writing $w=w_1 q+O_p(q^2)$,
    we have $w_1\equiv 0$ or $-1\pmod p$, and
    $z_4 - 1 = \frac{2+w_1}{2}q^7 + O_p(q^8)$ has nonzero
    $q^7$-coefficient.
  \item $\mathcal{I}$ contains $c$ and is closed under every
    $R_n$ ($n\ne 2$), with no application producing the zero vector or
    $\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
For the real bound in~(1), set $E_n = 16\tilde L_n \pm \tilde J_n$
with either sign. At $n=3$, $\tilde L_3 = 1$ and
$|\tilde J_3| = |\delta - U| \le 2 + O_\R(q^{42})$, so
$E_3 \in (13,19)$; by \eqref{par:eq-step45}, $E_4, E_5 = 16 + O_\R(q^6)$.
Thus $E_3, E_4, E_5 \in [12,20]$ for large $N_0$, so $E_4 > E_3/2$, $E_5 > E_4/2$. From
\eqref{par:eq-rec},
\[
  E_{n+3} - \frac{1}{2}E_{n+2}
  = \frac{1}{2}\Bigl(E_{n+2} - \frac{1}{2}E_{n+1}\Bigr)
    + \Bigl(\frac{1}{4} - i\Bigr)\Bigl(E_{n+1} - \frac{1}{2}E_n\Bigr)
    + \Bigl(\frac{1}{8} - \frac{i}{2} + j\Bigr) E_n.
\]
All three multipliers are positive for small $|q|$, so induction gives
$E_n > 0$ for all $n\ge 3$ and both signs. Adding the two inequalities
gives $\tilde L_n > 0$; comparing them gives
$|J_n/L_n| = |\tilde J_n/\tilde L_n| < 16$.

For the $p$-adic bounds, $\tilde L_4 = 1 + O_p(q^6)$, and
$\tilde L_5 = \tilde L_4 - i\tilde L_3 + j\tilde L_2 = 1 + O_p(q^6)$
since $\tilde L_2 = 1 + aU \in \Z_{(p)}$. Dividing \eqref{par:eq-rec}
by $L_{n-1}$ then gives $L_n/L_{n-1} = 1 + O_p(q^6)$ inductively for
all $n\ge 4$. Put $D_n = J_n/L_n = z_n - 1$. Subtracting $D_{n-1} L_n$ from $J_n$ yields
\[
  D_n - D_{n-1}
  = -i\frac{L_{n-2}}{L_n}(D_{n-2}-D_{n-1})
    + j\frac{L_{n-3}}{L_n}(D_{n-3}-D_{n-1}).
\]
Since $D_3\in\Z_{(p)}$ and $D_4, D_5 \in q^6\Z_{(p)}$, induction from
$n=6$ gives $D_n - D_{n-1} = O_p(q^{12})$ for all $n\ge 6$. Thus
$z_n\in\Z_{(p)}$ and
$z_n - 1 = D_5 + O_p(q^{12}) = -\frac{1}{2}q^6 + O_p(q^7)$ for all
$n\ge 5$, proving~(1) and~(2).

For~(3), dividing $\tilde J_4$ by $\tilde L_4 = 1 + O_p(q^6)$ in
\eqref{par:eq-step45} with $\lambda = q + O_p(q^9)$ and
$\theta^{-1} = -q^6 - q^7 + O_p(q^8)$ gives
\[
  z_4 - 1 = \frac{(1-U) - q(1+U)}{2}(-q^6 - q^7) + O_p(q^8)
          = \frac{U-1}{2}q^6 + U q^7 + O_p(q^8).
\]
The three values of the $q^6$-coefficient follow from $U-1=w/(1-w)$. When $w
= w_1 q + O_p(q^2)$,
the degree-$7$ coefficient of $z = t + dw$ is
$1 + 2w_1 \equiv \pm 1\pmod p$, so $w_1 \equiv 0$ or $-1\pmod p$.
Substituting $U = 1 + w_1 q + O_p(q^2)$ gives
$z_4 - 1 = \frac{2+w_1}{2}q^7 + O_p(q^8)$ with nonzero
$q^7$-coefficient.

For~(4), $1-w\ge 1/2$ on $\mathcal{I}$, so $R_3$ is defined there. Both $z_2
= 1-1/a = 2 + O(q^{42})$ and every $z_n$ ($n\ge 3$) are
uniformly bounded over $\R$ and integral at $p$. Expanding
$B(t+dz_n) = 1 + q/v^2 + q^2(t+dz_n)/v^3$ with
$z_n = z_{n,0} + q z_{n,1} + O_p(q^2)$ gives
\begin{equation}\label{par:eq-Bexp}
  B(t+dz_n) = 1 + q - q^2 + q^3 - q^4 + q^5 - q^6 + q^7
              + (-1 - 2z_{n,0})q^8 + (1 - 2z_{n,1})q^9 + O_p(q^{10}).
\end{equation}
Over $\R$, $B(t+dz_n) = 1 + q + O_\R(q^2)$ lies strictly inside
$[v/(1-u), 1/(1-u)] = [-1+O_\R(q), 1-q+O_\R(q^2)]$ since $q<0$; at
$p$, the first eight coefficients are $\pm 1$. Hence
$c = B(t+dz_2)\in\mathcal{I}$ and $R_n(\mathcal{I})\subset\mathcal{I}$
for all $n\ge 3$.
\end{proof}

Every suffix of a word $W$ in the $R_n$ with $n\ne2$ sends $(c,1)^\top$ to a
column with nonzero second entry and affine coordinate in $\mathcal I$. In
particular $W$ cannot annihilate $(c,1)^\top$. When reading from the left we
treat the terminal $c$ as an exceptional letter with parameter $z_2=1-1/a$.

\section{Recognizing a digit}\label{sec:parsing}

Call $z\in\Q$ \emph{live} if $z = W(c)$ for some (possibly empty) word
$W$ in $\{R_n : n\ne 2\}$. By Lemma~\ref{lem:returns} and
Propositions~\ref{par:prop-hinge}--\ref{par:prop-waits}, $\{T,IO\}$ is
mortal if and only if $k = F^6\mathcal{H}(Y - K(1+a))$ is live.

At a reading position the point has the form $F^m\mathcal{H}(x)$ with
$0\le m\le 6$ (Section~\ref{sec:control} uses $m=0$, and $m=6$ at $k$
or immediately after $R_3$). For the soundness direction assume a
five-digit window
\begin{equation}\label{par:eq-five}
  x = d_0 + r d_1 + r^2 d_2 + r^3 d_3 + r^4 d_4 + r^5 y,
\end{equation}
with $d_0,\dots,d_4\in\Z$, $|d_l|\le D_{\max}$, $|y|\le Y_{\max}$ in
$\R$, and $y\in\Z_{(p)}$, where $D_{\max}, Y_{\max}$ are fixed before
$N_0$ and $p$, subject to two local rules before any further writes:
\begin{enumerate}
  \item[(i)] if $d_l < 0$ then $d_{l+1} \ge -1$ ($0\le l\le 3$);
  \item[(ii)] if $(d_0,d_1) = (1,-2)$ then $d_2 = 0$.
\end{enumerate}

\begin{lemma}[Parsing lemma]\label{lem:parse}
Let $0\le m\le 6$ and $x = d_0 + r x'$.
\begin{enumerate}
  \item[\emph{(a)}] For every $x'\in\Q$ and $d_0\in\{0,1\}$, with no
    five-digit hypothesis, $F^m\mathcal{H}(x)$ is live whenever one of
    the following holds:
    \begin{enumerate}
      \item[\emph{(1)}] $\mathcal{H}(x')$ is live;
      \item[\emph{(2)}] $d_0 = 0$ and $\mathcal{H}(x' + \Sigma)$ is live;
      \item[\emph{(3)}] $d_0 = 1$, $x' + \Sigma = Y - K(\delta + z)$
        for some $z\in\Q\setminus\{1\}$ (in particular if $v_p(z)\ge 1$),
        and $F^6\mathcal{H}(Y - K\varphi(z))$ is live, where
        $\varphi(z) = z/(z-1)$;
      \item[\emph{(4)}] $d_0 = 1$ and
        $x' + \Sigma = Y - K(\delta + 1 - a)$.
    \end{enumerate}
  \item[\emph{(b)}] Assume $x$ satisfies \eqref{par:eq-five} together
with~(i) and~(ii). Choose $N_0$ and then $p$ sufficiently large in terms of
    $D_{\max},Y_{\max}$ and the fixed rational functions $\Sigma,Y,K,a$. If $W$
    witnesses that $F^m\mathcal{H}(x)$ is live, then $d_0\in\{0,1\}$ and one
    of~(1)--(4) holds, with
$v_p(z)\ge 1$ and $d_1=-1$ in~(3), and $d_1=-3$ in~(4). In~(1)--(3) a proper
    suffix of $W$ witnesses the continuation. Case~(3) uses $R_3$; case~(4) ends
    at $c$.
\end{enumerate}
\end{lemma}

For part~(a), the table of three words gives~(1) and~(2). For~(3) and~(4) use
\eqref{par:eq-gateid}. In~(3), $z\ne 1$ makes $w=\varphi(z)$ finite
with $w\ne 1$ and $\varphi(w)=z$. Proposition~\ref{par:prop-hinge}(3)
gives $R_3(F^6\mathcal{H}(Y-Kw)) = B F^6\mathcal{H}(x'+\Sigma)$. Applying
$F^m G^5 F^2$ yields $F^m\mathcal{H}(x)$. In~(4),
$z_2 = 1-1/a = \delta + 1 - a$ gives $F^m G^5 F^2(c) = F^m\mathcal{H}(x)$.
The rest of this section proves part~(b).

\subsection{Counting runs of \texorpdfstring{$F$}{F}}\label{par:peeling}

Suppose $W(c) = F^m\mathcal{H}(x)$. Number the non-$F$ letters from zero,
reading from the left. Each is $G$, an exceptional return $R_n$ with $n\ge3$,
or the terminal $c$. Let $f_j$ count all occurrences of $F$ to the left of
letter $j$, so $0\le f_0\le f_1\le\dots$.
Set the adjusted counts $n_j = f_j - m \ge -6$ and running exponents
$e_j = n_j - j$; thus $e_j \ge -6 - j$ and $e_{j+1} \ge e_j - 1$.

Define remainders by $P^{(0)} = \mathcal{H}(x)$ and, while letter $i$
is $G$, $P^{(i+1)} = (P^{(i)} - v^{e_i})/q$. If the first $i$
non-$F$ letters are $G$ and the suffix from letter $i$ evaluates to
$y_i\in\mathcal{I}$, then
\[
  F^m\mathcal{H}(x) = \sum_{j=0}^{i-1} u^j v^{f_j} + u^i v^{f_i} y_i,
\]
so division by $v^m$ and subtraction of the first $i$ terms in the recursion give
$P^{(i)} = v^{e_i} y_i$.

Suppose by induction that $e_0,\dots,e_{i-1}$ are bounded
independently of $N_0$ and $p$, and $i\le 28$. In $v = -1 + q^8\Sigma$,
we may replace $\Sigma$ by $(1-q^7)^{-1}$: even truncating at
$r^4$ changes $v$ only by $O(q^{43})$. The unknown tail $r^5 y$
enters $\mathcal{H}(x)$ only at degree $6+35=41$. Thus $P^{(i)}$ has an exact finite jet
\[
  P^{(i)} = \sum_{k=0}^{36-i} P^{(i)}_k q^k + O_p(q^{37-i})
\]
whose integer coefficients $P^{(i)}_k$ depend only on
$(e_0,\dots,e_{i-1})$ and the exposed digits among $d_0,\dots,d_4$,
hence are bounded independently of $N_0$ and $p$. Over $\R$,
$P^{(i)} = P^{(i)}_0 + O_\R(q)$. We use coefficients through degree
9 at $i=27$ and through degree 8 at $i=28$.

We compare jets at $p$ one coefficient at a time. Once the coefficients below
degree $k$ agree in $\Z$, subtract the common terms, divide by $q^k$ and
reduce modulo $p$. If $p$ exceeds the bound on the absolute difference, the
coefficients of degree $k$ agree in $\Z$ as well. Put $s=P^{(i)}_0$.
At index $i$ there are two cases:
\begin{itemize}
  \item \emph{Letter $i$ is $G$:} $P^{(i)} = v^{e_i} + q v^{e_i-1} y'_i$
    with $y'_i\in\mathcal{I}$. Expanding modulo $q^9$ at $p$ via
    $v^e = (-1)^e(1 - eq^8 + O_p(q^{15}))$ gives
    $P^{(i)}_k \equiv \pm 1\pmod p$ sequentially for $k=0,\dots,7$,
    with $s=(-1)^{e_i}$, and then in degree~$8$
    \[
      e_i \equiv \pm 1 - s P^{(i)}_8 \pmod p.
    \]
  \item \emph{Letter $i$ is an exception ($R_n$, $n\ge 3$, or $c$):}
    $P^{(i)} = v^{e_i} B(t + dz_n)$ with
    $z_n = z_{n,0} + q z_{n,1} + O_p(q^2)$. By \eqref{par:eq-Bexp},
    comparison through degree~$7$ gives
$(P^{(i)}_0,\dots,P^{(i)}_7) = s(1,1,-1,1,-1,1,-1,1)$. Degrees~$8$ and~$9$
    then give, respectively,
    \begin{equation}\label{par:eq-exc89}
      e_i \equiv -1 - 2z_{n,0} - s P^{(i)}_8 \pmod p,
      \qquad
      s P^{(i)}_9 \equiv 1 - e_i - 2z_{n,1} \pmod p.
    \end{equation}
\end{itemize}
At $i=0$, $P^{(0)}_6 = 1 - 2d_0$, so lifting degree~$6$ forces
$d_0\in\{0,1\}$.

We determine the possible pairs $(z_{n,0},z_{n,1})$ in~\eqref{par:eq-exc89}.
At $n=2$, $z_2 = 2 + O_p(q^{42})$ gives $(2,0)$; at $n\ge 4$,
Proposition~\ref{par:prop-waits} gives $(1,0)$. At $n=3$,
$z_3 = w/(w-1) + O_p(q^{42})$. For $w$ integral at $p$, the two
signs of $t+dw$ in degrees 6 and 7 let us write
$w=w_0+w_1q+O_p(q^2)$ with $w_0,w_1\in\{0,-1\}$. This gives the
pairs $(0,0)$, $(0,1)$, $(\frac12,0)$ and $(\frac12,\frac14)$.
If $v_p(w)=-k<0$, then
$w/(w-1) = 1 + w^{-1} + O_p(q^{2k})$ gives $z_{3,0}=1$. A nonzero
$z_{3,1}$ requires $k=1$. In that case the degree-$5$ sign of $t+dw$ forces
$w = q^{-1} + O_p(1)$ and hence $z_{3,1} = 1$.

\paragraph{Lifting congruences to $\Z$.}
Lifting degrees $0,\dots,7$ in order gives $P^{(i)}_k\in\{\pm 1\}$ in
$\Z$ for large $p$. In particular $|P^{(i)}_0| = 1$, so
$|P^{(i)}| \ge 1/2$ over $\R$ for large $N_0$. Since
$y_i\in\mathcal{I}\subset(-2,2)$, any $e_i \ge 0$ satisfies
$|v|^{e_i} > 1/4$. As $|v| \le 1 - \frac{1}{2}q^8$ for large $N_0$,
Bernoulli's inequality $(1 - \frac{1}{2}q^8)^{e_i} \le
(1 + \frac{1}{2}e_i q^8)^{-1}$ gives $e_i < 6/q^8 < 6(N_0+1)^8$.
Together with $e_i\ge -6-i$, this gives $|e_i|<6(N_0+1)^8$.
Take $p$ larger than the resulting comparison bounds (after
clearing the denominators $2$ and $4$ in \eqref{par:eq-exc89}). The
degree-$8$ congruence is then an equality in $\Z$ and bounds $|e_i|$
independently of $N_0$ and $p$. For an exception, cancel degree~$8$ and
divide by $q^9$. The degree-$9$ congruence now holds in $\Z$. This excludes
$(z_{3,0},z_{3,1})=(\frac12,\frac14)$, since $2z_{3,1}$ must be integral.
Hence $2z_{n,0}\in\{0,1,2,4\}$ and
$2z_{n,1}\in\{0,2\}$, with $2z_{n,1}=2$ possible only when
$2z_{n,0}\in\{0,2\}$.

\subsection{The finite prefix calculation}\label{par:census}

We enumerate prefixes by the integer recursion \code{checked} in
\lean{MatrixMortality/ReturnSpelling}{ReturnSpelling}.
Expand $v^e = (-1)^e(1 - q^8/(1-q^7))^e$ through degree~$36$. In $\mathcal
H(0)$ the terms are $q^j v^{-b_j}$, where $b_j$ repeats
$0,1,2,3,4,5,4$. Digit $d_l$ adds $d_l q^{7l+6}(v^{-5}-v^{-4})$.

Start at $i=0$, floor $\mathrm{lo}=-6$, and jet
$P^{(0)} = \mathcal{H}(d_0)$ for $d_0\in\{0,1\}$. Reaching $i=28$ constitutes
failure. At step $i<28$ proceed as follows.
\begin{enumerate}
  \item Prune unless $P^{(i)}_0,\dots,P^{(i)}_7\in\{\pm 1\}$.
  \item At $i\equiv 5\pmod 7$, let $\tilde P^{(i)}$ be the provisional
    jet before introducing $d_l$ ($l=(i+2)/7$). Adding
    $d_l q^8(v^{-5}-v^{-4})$ changes $\tilde P^{(i)}_8$ by $-2d_l$,
    leaves $\tilde P^{(i)}_9$ unchanged, and updates all higher
    coefficients through degree $36-i$. Every valid $G$ or exception
    satisfies $|\tilde P^{(i)}_8 - 2d_l| \le |e_i|+5$ and
    $|e_i| \le \max(6+i, |\tilde P^{(i)}_9|+3)$, so branch over all
    integers $d_l$ with
    \[
      2|d_l| \le |\tilde P^{(i)}_8|
                 + \max\bigl(6+i, |\tilde P^{(i)}_9|+3\bigr) + 5,
    \]
    discarding $d_l < -1$ when $d_{l-1}<0$ by rule~(i).
  \item Allow an exponent $e$ when $e\ge\mathrm{lo}$ and
    $(-1)^e = s = P^{(i)}_0$. At $i=7$, if the seven
    counts $(n_0,\dots,n_6)$ match one of the three words in
    Section~\ref{par:hinge} and $e\ge 0$, stop the branch as a
    completed ordinary instruction.
\item For $G$ ($e = \pm 1 - s P^{(i)}_8$), require $e \le |P^{(i)}_9| + 2$
  unless $i\equiv 4\pmod 7$, when a fresh digit enters $P^{(i)}_9$. Indeed,
  since $v^e$ has zero
    $q^9$-coefficient, $P^{(i+1)}_8 = P^{(i)}_9$, so
    $e_{i+1}\le |P^{(i)}_9|+1$ whether step $i+1$ is $G$ or an
    exception, and $e_i \le e_{i+1}+1$. Recurse with $i+1$, floor
    $e-1$, and $P^{(i+1)} = (P^{(i)}-v^e)/q$.
  \item For an exception ($e = -1 - \nu - s P^{(i)}_8$ with
$\nu = 2z_{n,0}\in\{0,1,2,4\}$) with sign pattern $s(1,1,-1,1,-1,1,-1,1)$,
    accept if the counts are $(0,0,0,0,0,2)$
    (the intended gate). Fail if $i\equiv 4\pmod 7$. Otherwise require
    $1 - e - s P^{(i)}_9$ to be $0$, or $2$ when $\nu\in\{0,2\}$.
\end{enumerate}

At an ordinary stop, $n_7\ge7$ supplies the trailing $F$'s.
Thus $W=F^m U_0 W'$, with $U_0$ the indicated seven-$G$ word and
$W'$ a proper suffix. Let $b_0$ be the bit and $\sigma'$ the addition
($0$ or $\Sigma$) in its row. Cancelling $F^m$ and comparing
$\mathcal H(d_0+rx')=U_0(W'(c))$ with that row gives
\[
        W'(c)-\mathcal H(x'+\sigma')=\frac{\gamma}{r}(d_0-b_0).
\]
The left side is integral at $p$, whereas $v_p(\gamma/r)=-1$.
Hence $d_0=b_0$ and $W'$ witnesses~(1) or~(2).

The search visits $2{,}301$ prefixes, counting both roots and every call to
step~1, including rejections. The proof of \code{checked} excludes both
failure conditions: no unfinished branch reaches depth~$28$ and no exception
reaches $i\equiv4\pmod7$. Apart from the gate $(0,0,0,0,0,2)$, precisely five
candidates remain (Table~\ref{par:tab-exc}).

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Adjusted counts $(n_0,\dots,n_i)$ & Digits $(d_0,\dots,d_l)$ & $z_{n,0}$ \\
\midrule
$(0,0,0,0,0,0)$ & $(1,0)$ & $0$ \\
$(0,0,0,0,0,0)$ & $(1,-1)$ & $1$ \\
$(2,2,2,2,2,2,3,7,10,10,10,10,10)$ & $(1,-1,D')$, $D'\in\{0,1,2\}$ & $D'$ \\
\bottomrule
\end{tabular}
\caption{All surviving exceptions outside $(0,0,0,0,0,2)$ in the
depth-$28$ search (counts include the exception itself).}\label{par:tab-exc}
\end{table}

\subsection{The five exceptions and the intended gate}\label{par:exceptions}

For each candidate in Table~\ref{par:tab-exc}, invert the prefix:
\[
  z_n = \frac{1}{d}\left(
    B^{-1}\!\left(\frac{\mathcal{H}(x) - \sum_{j<i} q^j v^{n_j-j}}
                       {q^i v^{n_i-i}}\right) - t
  \right).
\]
Using $Y = r + O(r^2)$, $K = 1 + O(r^6)$, and
$v = -1 + q^8/(1-r) + O(q^{43})$, exact division gives the first three
coefficients of $z_n$ in the three rows: $(0,1,-1)$, $(1,1,-1)$, and
$(D',0,5)$.
\begin{itemize}
  \item \emph{Row~2} ($z_n = 1 + q - q^2 + O(q^3)$):
    $v_p(z_n-1)=1<6$ forces $n=3$ by Proposition~\ref{par:prop-waits},
    and $t + d\varphi(z_3-\delta)$ has coefficient~$5$ in degree~$6$,
    violating membership in $\mathcal{I}$.
  \item \emph{Row~3, $D'=1$} ($z_n = 1 + 5q^2 + O(q^3)$):
    $v_p(z_n-1)=2<6$ again forces $n=3$, and $t + d\varphi(z_3-\delta)$
    has coefficient $1 + \frac{2}{5} = \frac{7}{5}$ in degree~$4$.
  \item \emph{Row~3, $D'=2$} ($z_n = 2 + 5q^2 + O(q^3)$):
    constant term~$2$ forces the endpoint $n=2$, but
    $z_2 = 2 + O(q^{42})$ has zero quadratic term.
\end{itemize}

In the two remaining cases (Row~1, and Row~3 with $D'=0$), $z_{n,0}=0$
forces $n=3$. In Row~1 put $D=d_2$. We need $\mathcal H(x)$ only through
degree~$25$, whereas $d_3$ first enters in degree~$27$. Since $D$ enters
$z_3$ in degree~$7$ and $d$ has order six, the coefficients of
$t+d\varphi(z_3-\delta)$ through degree~$18$ are affine in $D$. Direct
division yields the preimage
coefficients:
\begin{align*}
  \text{Row~1 (deg.\ $0\dots 18$):}\quad
    &(1,-1,1,-1,1,-1,1,-1,-7,6,-5,4,-3,\\
    &\phantom{(}2D-2,\; 4D-7,\; 2D-10,\; 20,\; -31,\; 13), \\
  \text{Row~3, $D'=0$ (deg.\ $0\dots 9$):}\quad
    &(1,-1,1,-1,1,-1,1,1,-17,4).
\end{align*}
The preimage must itself be live. Test it from floor $\mathrm{lo}=0$, without
assuming a word boundary or imposing the ninth-coefficient test or the
lookahead bound. For a jet of length $M$, the test fails if $M-8$ steps of
$G$ survive. Prune a branch unless its first eight entries are $\pm1$. If the
exception sign pattern holds, the test fails as soon as some
$\nu\in\{0,1,2,4\}$ gives an $e=-1-\nu-sP_8$ satisfying the floor and parity
conditions. Otherwise recurse on each allowed $G$-step $e=\pm1-sP_8$ with
floor $e-1$. After removal of explicit powers of $q$, the inversions divide
only by units. The preceding lifting argument therefore applies with the
initial bound $|D|\le D_{\max}$.

In Row~1, the alternating signs $(1,-1,\dots,1,-1)$ keep
$P^{(i)}_1 = -P^{(i)}_0$ through $i=5$: the $q^8$-term of $v^{e_j}$ first
reaches degree~$1$ at index $j+7$. Thus no exception occurs for $i\le5$.
Likewise no $q^{15}$-term enters $P^{(i)}_8$ through $i=6$.
At $i=0$, $P^{(0)}_8 = -7$ gives $e_0 = 7\pm 1 \ge 6$, so
$e_5 \ge e_0 - 5 \ge 1$. But $P^{(5)}_8 = 2D-2$ and $s_5=-1$
give $e_5 = 2D-2\pm 1$, forcing $D\ge 1$. At $i=6$, $P^{(6)}_8 = 4D-7$
and $s_6=1$ give $e_6 \le 8 - 4D$ (whether $G$ or an exception),
contradicting $e_6 \ge e_5 - 1 \ge 2D - 4$ if $D\ge 3$. The recursion from
floor zero eliminates the three remaining jets at depths $11$ (Row~1,
$D=1,2$) and $2$ (Row~3, $D'=0$). See \code{blocked\_preimages} in
\lean{MatrixMortality/ReturnSpelling}{ReturnSpelling}.

\paragraph{The intended gate.}
At $(0,0,0,0,0,2)$, substituting $y = Y - K z_n$ into
\eqref{par:eq-gateid} gives
$\mathcal{H}(d_0 + rx') = \mathcal{H}(1 + r(Y - Kz_n - \Sigma))$.
Injectivity of $\mathcal{H}$ forces $d_0 = 1$ (since $d_0\in\{0,1\}$
and $d_0 - 1 \equiv 0\pmod{q^7}$) and $z_n = (Y - \Sigma - x')/K$,
whence $z_{n,0} \equiv -1 - d_1\pmod p$. After multiplication by two, both
sides are integers whose difference has absolute value less than $p$, since
$|d_1|\le D_{\max}$ and $p>2D_{\max}+6$. Thus $z_{n,0}=-1-d_1$. In particular
$z_{n,0}\ne\frac12$.
\begin{itemize}
  \item $z_{n,0} = 1$ forces $d_1 = -2$, hence $d_2 = 0$ by rule~(ii).
    The linear $r$-terms of $Y = r + O(r^2)$ and $\Sigma = 1 + r + O(r^2)$
then cancel, giving $z_n - 1 = O_p(q^{14})$. For $n\ge4$ this contradicts
    $v_p(z_n-1)\le7$ in Proposition~\ref{par:prop-waits}(2)--(3). For $n=2$ we
    have $z_2\equiv2$. Finally $z_3-1=\delta+(w-1)^{-1}$ has valuation at most
    six, since $v_p(\delta)\ge42$ and $v_p(w-1)\ge-6$.
  \item $z_{n,0} = 2$ forces $n=2$ ($c$), giving
    $x' + \Sigma = Y - K(\delta + 1 - a)$, case~(4), with $d_1=-3$.
  \item $z_{n,0} = 0$ forces $n=3$. Put $z = z_3 - \delta$; then
    $v_p(z)\ge 1$, $x' + \Sigma = Y - K(\delta + z)$, and
    $d_1=-1$. The preimage is
    $t + d\varphi(z) = F^6\mathcal{H}(Y - K\varphi(z))$, giving
    case~(3) with a strictly shorter witness word.
\end{itemize}
This proves Lemma~\ref{lem:parse}.

\section{A reader that forgets its state}\label{sec:control}

The reader of Lemma~\ref{lem:parse} reads one digit at a time in radix $r$.
After a zero it may add $\Sigma$ to the tail. At a one it may reflect or
stop. A reflection erases the control state.

We choose $Y,K,\Sigma,a$ so that between reflections the reader must check
its input against a \emph{plan}, a schedule of signed pulses in a regular
language (Lemma~\ref{lem:control}). The reader chooses where to write, but
each write adds the whole of $\Sigma$. Even a write meant to record a single
bit must therefore be consistent with all the other terms of $\Sigma$.

From Sections~\ref{sec:spatial} and~\ref{sec:parsing} we keep
$\Sigma,Y,K,a$, $\delta=a-1/a$, $\varphi$, $\mathcal H$, $F$, the
radix $r$, the prime $p$ and the notion of a live point; we reassign the
other symbols. Write $v_p$ for the valuation at $p$, so
$v_p(r)=7$. Of the constants $h,\ell$ of Lemma~\ref{lem:length} we
use only
\begin{equation}\label{ctl:eq-h}
       2h\ge 10^5,\qquad 1.862\,h<\ell<1.863\,h .
\end{equation}

\subsection{The reader}\label{ctl:reader}

Call a rational $z$ a \emph{live datum} if $F^6\mathcal H(Y-Kz)$ is
live. The pair $T,IO$ is mortal exactly if $1+a$ is a live datum, and
a reflection with parameter $z$ leads to the datum $\varphi(z)$.

A \emph{run} on $z$ starts with the tail $\vartheta_0=Y-Kz$. At position
$n\ge0$ it reads a bit
$b_n$ and passes from $\vartheta_n$ to
\begin{align*}
 \vartheta_{n+1}&=(\vartheta_n-b_n)/r
        &&\text{(read)},\\
 \vartheta_{n+1}&=\vartheta_n/r+\Sigma
        &&\text{(write at $n+1$, only after $b_n=0$)},\\
 \vartheta_{n+1}&=(\vartheta_n-1)/r+\Sigma
        &&\text{(gate at $n+1$, only after $b_n=1$)}.
\end{align*}
A gate ends the run. Its \emph{parameter} is the rational $z'$ with
$\vartheta_{n+1}=Y-K(\delta+z')$. It is a \emph{finish} if $z'=1-a$
and a \emph{reflection} if $v_p(z')\ge1$. If $S$ is the set of
positions of the writes made so far, the gate included, then by
induction
\begin{equation}\label{ctl:eq-tail}
   r^n\vartheta_n=Y-Kz+\sum_{s\in S,\ s\le n}r^s\Sigma
        -\sum_{i<n}b_ir^i .
\end{equation}
A write at $s$ contributes $r^s\Sigma$. Its first digit occurs at $s$, but
the reader makes the decision one digit earlier, at $s-1$.

By Lemma~\ref{lem:parse}(a), a run ending in a finish proves $z$ live. So
does a run ending in a reflection with $\varphi(z')$ live. The converse,
Lemma~\ref{lem:parse}(b), applies one digit at a time under the five-digit
hypothesis. The first digit must be a bit, and the witness must continue with
a read, a write or a gate. A gate needs a one followed by $-1$ for a
reflection, or by $-3$ for a finish. Indeed the tail after the one is
$Y-\Sigma-K(\delta+z')$, which is $-1-z'$ modulo $p$.

\subsection{Plans and the control lemma}\label{ctl:interface}

Measure time in radix-$r$ digits. A \emph{frame} has $L$ digits,
with $L$ chosen in Lemma~\ref{ctl:lem-offsets}; a \emph{frame
boundary} is a multiple of $L$. Arithmetic uses a \emph{tick} of two
frames:
\[
            Z=r^{2L},\qquad H=2hL,\qquad \Lambda=2\ell L .
\]
A \emph{segment} is a run from position zero to its gate at a frame
boundary $E>0$.

\begin{definition}[Plans]\label{ctl:def-plan}
A \emph{plan} $P$ consists of an \emph{end} $E$, a finite set of
\emph{pulses} $(s,e)$ with $s$ a frame boundary and $e=\pm1$, and one
of four types. The \emph{short plan} has $E=H$ and no pulses. The other three
types are \emph{long} plans, subject to the following conditions.
\begin{enumerate}
\item $E\ge180H$. Pulses lie at ticks $s\ge\Lambda$, and two pulses
  differ by at least $\Lambda$. All pulses satisfy $s\le E$, with the
  exceptions stated next.
\item An \emph{ordinary} plan ends at a tick. It may contain one
  additional pulse $(E+H,+1)$, the \emph{anticipated} pulse.
\item A \emph{launch} plan ends at a tick and has the single pulse
  $(E+\Lambda,+1)$.
\item A \emph{finish} plan has at least one pulse, and $E=s+L$ for
  its last pulse $s$.
\end{enumerate}
The long plans must belong to a fixed nonempty regular language $\mathcal P$,
specified in Section~\ref{sec:pulses}. A finite automaton reads one label per
frame. The label records the type of plan and the events at the frame
boundary. The label at $E$ also records any pulse beyond $E$.
\end{definition}

For a frame boundary $t$ let $\Pi_t=\Pi_t(P)$ be the sum of $er^s$
over the pulses with $s\le t$, plus $1+a$ if $P$ is a launch plan. Let
$\Pi=\Pi(P)$ be the sum over all pulses, plus $1+a$ for a launch plan
and $-r^E(1-a)$ for a finish plan. For a datum $z$ put
\[
    \rho_t=\frac{z-\Pi_t}{r^t}\quad(t<E),\qquad
    z_*=\frac{z-\Pi}{r^E},\qquad
    \mathfrak B=\{u\in\Z_{(p)}:\ |u|\le10^6\}.
\]
Thus $\rho_t$ is the residual datum at $t$ after subtraction of all
predictions through $t$.

\begin{lemma}[Control]\label{lem:control}
Let $\mathcal P$ be a nonempty regular language of long plans. There
are integers $L>10^5$, $0<\iota<10^{-5}L$ and $J_0$ with
$|J_0-1.9h|\le\frac12$, and rational functions $\Sigma$, $Y$, $K$,
$a$ of $r$ satisfying \eqref{par:eq-taylor}, all independent of $N_0$ and
$p$. For $N_0$ sufficiently large and then $p$ sufficiently large, the
following assertions hold.
\begin{enumerate}
\item[(a)] \emph{Completeness.} Let $z$ be any rational and $P$ the
 short plan or a plan in $\mathcal P$. If $z_*=1-a$, then $z$ is a live
 datum. If $v_p(z_*)\ge1$ and $\varphi(z_*)$ is a live datum, then $z$
 is a live datum.
\item[(b)] \emph{Soundness.} Let $\omega$ be a witness for a live
 datum $z$. There is a plan $P=P(z,\omega)$, short or in $\mathcal P$,
 such that the following hold at every frame boundary $t\le E$ for
 which $\rho_s\in r^L\mathfrak B$ at all frame boundaries $s<t$.
 \begin{enumerate}
 \item[(b1)] If $t<E$ and $\rho_t=e+e'r^{\iota}+r^Lu$ with integers
   $|e|,|e'|\le200$ and $u\in\mathfrak B$, then $e=e'=0$.
 \item[(b2)] If $t=E$ and $z_*=e+r^Lu$ with an integer $|e|\le200$ and
   $u\in\mathfrak B$, then either $e=0$ and $\varphi(z_*)$ is a live
   datum with a witness that is a proper suffix of $\omega$, or
   $z_*=1-a$.
 \end{enumerate}
\end{enumerate}
\end{lemma}

Part~(b) fixes a single plan for the entire segment. Its conclusions at a
boundary are conditional on the indicated expansion there and the bounds at
earlier boundaries. Section~\ref{sec:pulses} verifies these hypotheses one
pulse at a time. In (b1) a nonzero $e$ would indicate a missing pulse, an
extra pulse or a sign error at $t$. The
coefficient $e'$ tests the launch term at the one place where it does
not lie on a frame boundary. In (b2) the alternative $z_*=1-a$ gives $e=2$.
Section~\ref{sec:pulses} excludes it except for finish plans.

\begin{corollary}[Launch]\label{ctl:cor-launch}
In Lemma~\ref{lem:control}(b), if $z=1+a$ then $P$ is a launch plan.
The plan $P$ is not a launch plan if $z\in r^{H}\mathfrak B$, or if
$z=r^s(d+r^Lu)$ for a positive frame boundary $s$, an integer
$0<|d|<200$ and $u\in\mathfrak B$ with $|u|\le10^5$.
\end{corollary}
\begin{proof}
The construction below has $1+a=-x/(1+x^2)$ with $x=r^J$ and
$J=J_0L+\iota$. Hence $(1+a)/r^{t}\in r^L\mathfrak B$ for every frame
boundary $t<J_0L$, and
\[
   \frac{1+a}{r^{J_0L}}=-r^{\iota}+r^L\cdot\frac{r^{\iota+2J-L}}{1+x^2}.
\]
Also $J_0L<H\le E$ for every plan, and no plan has a pulse at or
before $J_0L$, because $J_0L<\Lambda$. Let $z=1+a$. If $P$ is not a
launch plan then $\rho_t=(1+a)/r^t$ for $t\le J_0L$, and (b1) at
$t=J_0L$ gives the contradiction $e'=-1$. Now let $P$ be a launch
plan, so $\rho_t=(z-1-a)/r^t$ for $t\le J_0L$. If $z\in r^H\mathfrak B$,
then (b1) at $J_0L$ applies with $e'=1$. If $z=r^s(d+r^Lu)$ with
$s<J_0L$, it applies at $t=s$ with $e=d$; if $s=J_0L$, with $e=d$ and
$e'=1$; if $s>J_0L$, at $J_0L$ with $e'=1$. The estimate on $(1+a)/r^t$ gives
the earlier boundary conditions; the bound on $u$ allows for the launch term.
\end{proof}

The only results of this section needed in Section~\ref{sec:pulses} are
Definition~\ref{ctl:def-plan}, Lemma~\ref{lem:control},
Corollary~\ref{ctl:cor-launch} and the formula $1-a=2+x/(1+x^2)$,
where $x=r^J$ and $J$ is not a multiple of $L$.

\paragraph{The segment identity.}
For each plan $P$ we shall define a finite set $S(P)$ of positions at
which the reader is to write, the largest being the gate at $E$. For every
$z\in\Q$ we shall have
\begin{equation}\label{ctl:eq-exact}
   Y-Kz+\sum_{s\in S(P)}r^s\Sigma
        =B_P+r^E\bigl(Y-K(\delta+z_*)\bigr),
\end{equation}
where $B_P$ is a polynomial in $r$ of degree less than $E$ with
coefficients in $\{0,1\}$ that does not depend on $z$. By
\eqref{ctl:eq-exact}, reading the bits of $B_P$ and writing at
$S(P)$ gives the gate parameter $z_*$ in
\eqref{ctl:eq-tail}; this is completeness. The same writes supply the signal
$K\Pi$ and implement the automaton for $\mathcal P$. For soundness we must
recover
one plan consistent with the writes for as long as the data satisfy
the hypotheses of part (b). Subsections
\ref{ctl:write}--\ref{ctl:layout} construct $\Sigma$, $Y$ and $S(P)$;
\S\ref{ctl:exact} proves \eqref{ctl:eq-exact};
\S\S\ref{ctl:guards}--\ref{ctl:induction} prove soundness.

\subsection{Trains and pins}\label{ctl:write}

The datum enters the tail as $-Kz$. To see a pulse $er^s$ as the digit $-e$
at $s$, we need $K$ to have constant term one. To cancel it we must add
$eKr^s$ using only copies of $\Sigma$. We give $K$ and the slow part of
$\Sigma$ the
common denominator $D=1+x+\dots+x^6$ in a variable $x=r^J$. A single write
can affect arbitrarily late digits. Seven writes spaced $J$ digits apart
multiply the response by $D$ and leave a polynomial. Such \emph{trains}
transmit bits of control. The remaining isolated writes, or \emph{pins},
occur in groups whose total contribution is a multiple of $K$ plus a
polynomial.

\paragraph{Parameters.}
Let $J_0$ be an integer with $|J_0-1.9h|\le\frac12$, and
\[
  J=J_0L+\iota,\qquad 0<\iota<10^{-5}L,\qquad x=r^J .
\]
By \eqref{ctl:eq-h}, $0.94999\,H<J<0.95001\,H$. The displacement $\iota$
separates different multiples of $J$ within a frame; a second
displacement $\eta$ separates two copies of every signal. With
\begin{gather*}
  V=1+r^{\eta},\quad f=1+x+x^2,\quad g=1+x^2,\quad
  D=1+x+\dots+x^6,\\
  U=fg,\qquad M=f^2-g^2=2x+x^2+2x^3,\qquad N=M-x^{-1}D,
\end{gather*}
define
\begin{equation}\label{ctl:eq-aK}
            a=-\frac fg,\qquad K=\frac{VU}{D}.
\end{equation}
Then $\delta=-M/U$ and $f-g=x$, so
\begin{equation}\label{ctl:eq-K}
  K\delta=-\frac{VM}{D},\qquad K(1+a)=-\frac{Vxf}{D},\qquad
  K(1-a)=\frac{Vf(f+g)}{D}.
\end{equation}
The Laurent polynomial $N$ has coefficients $-1,-1,1,0,1,-1,-1$ at
the exponents $-1,\dots,5$. Since $U(1-x)=1+x^2-x^3-x^5$ and
$1/D=(1-x)/(1-x^7)$, the series of $K$ in $r$ has bounded integer
coefficients, and
\begin{equation}\label{ctl:eq-Klead}
        K=1+r^{\eta}+O(r^J).
\end{equation}

A \emph{phase} is an offset within a frame. Figure~\ref{ctl:fig-frame} gives
the allowed intervals for the offsets: one pair of
\emph{slots} $s_i^\pm$ for each wire $i$ and one or two private
phases $b$ for each test, as listed in
\S\ref{ctl:controller}. Lemma~\ref{ctl:lem-offsets} fixes the values.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(404,67)
  \small
  \put(18,33){\line(1,0){368}}
  \put(18,29){\line(0,1){8}}
  \put(386,29){\line(0,1){8}}
  \put(14,33){\makebox(0,0)[r]{$0$}}
  \put(390,33){\makebox(0,0)[l]{$1$}}
  \put(25.4,33){\line(0,1){9}}
  \put(25.4,33){\circle*{3}}
  \put(25.4,50){\makebox(0,0){$\eta$}}
  \put(25.4,62){\makebox(0,0){\scriptsize$(.019,.021)$}}
  \put(35.5,24){\line(0,1){9}}
  \put(35.5,33){\circle*{3}}
  \put(35.5,16){\makebox(0,0){$s_i^-$}}
  \put(35.5,3){\makebox(0,0){\scriptsize$(.045,.050)$}}
  \put(73.2,33){\line(0,1){9}}
  \put(73.2,33){\circle*{3}}
  \put(73.2,50){\makebox(0,0){$k_0$}}
  \put(73.2,62){\makebox(0,0){\scriptsize$(.149,.151)$}}
  \put(110,24){\line(0,1){9}}
  \put(110,33){\circle*{3}}
  \put(110,16){\makebox(0,0){$\alpha_0,\alpha_1$}}
  \put(110,3){\makebox(0,0){\scriptsize$(.245,.255)$}}
  \put(193.72,33){\line(0,1){9}}
  \put(193.72,33){\circle*{3}}
  \put(193.72,50){\makebox(0,0){$s_i^+$}}
  \put(193.72,62){\makebox(0,0){\scriptsize$(.475,.480)$}}
  \put(294,31.5){\rule{36.8pt}{3pt}}
  \put(312.4,24){\line(0,1){9}}
  \put(312.4,16){\makebox(0,0){$b$}}
  \put(312.4,3){\makebox(0,0){\scriptsize$(.75,.85)$}}
\end{picture}
\caption{One frame, in units of $L$. The two copies of the signal
are compared at $0$ and $\eta$. The first slot $s_i^-$ of each wire
and the pins near $k_0$ precede the challenge positions
$\alpha_0<\alpha_1$. The second slots $s_i^+$ precede all private
tests at $b$. Dots mark the midpoints of the narrow intervals.}
\label{ctl:fig-frame}
\end{figure}

\noindent Put
\[
   R=H-k_0,\qquad C=-r^{\alpha_0}-r^{\alpha_1},\qquad
   \Delta_i=s_i^+-s_i^- .
\]

\paragraph{The write and the origin.}
The write is
\begin{equation}\label{ctl:eq-Sigma}
   \Sigma=A+r^{R}\Bigl(r^{-1}+C+\frac{VN}{D}\Bigr),
\end{equation}
where $A$ is a polynomial of degree less than $R$, equal to
$1+r+\dots+r^{19}$ plus finitely many terms $\pm r^{\beta}$ with
distinct exponents $\beta>200$, the \emph{taps} of delay $\beta$.
Table~\ref{ctl:tab-taps} lists the taps. Thus a write at $s$, also
called an \emph{activation} at $s$,
\begin{enumerate}
\item adds one to each of the twenty digits $s,\dots,s+19$;
\item adds the sign of each tap at $s+\beta$;
\item adds one at $s+R-1$, the \emph{marker};
\item subtracts one at $s+R+\alpha_0$ and at $s+R+\alpha_1$;
\item adds the \emph{sustained response} $r^{s+R}VN/D$, which begins
  at $s+R-J$ and continues indefinitely with bounded integer coefficients
  on the multiples of $J$ and their shifts by $\eta$.
\end{enumerate}
Effects (1) and (2) are complete before $s+R$.

Let $E_0$ be a polynomial of degree less than $L$ with coefficients in
$\{0,1\}$, the \emph{background} of a frame; it begins $0,1,0,\dots$
and is specified in \S\S\ref{ctl:exact}--\ref{ctl:guards}. The origin
is
\begin{equation}\label{ctl:eq-Y}
     Y=\frac{E_0-r^L\Sigma}{1-r^L}+C ,
\end{equation}
so that \eqref{par:eq-taylor} holds. A write at each positive frame boundary
cancels the corresponding copy of $-\Sigma$ in $Y$. For $n\ge0$,
\begin{equation}\label{ctl:eq-periodic}
  Y+\sum_{k=1}^{n}r^{kL}\Sigma
     =E_0\,(1+r^L+\dots+r^{(n-1)L})+C+r^{nL}(Y-C),
\end{equation}
because $(1-r^L)\sum_{k=1}^nr^{kL}\Sigma=(r^L-r^{(n+1)L})\Sigma$. We call
these writes \emph{compulsory} and omit the cancelling terms below. After $n$
of them the
tail is again the periodic background, except that the two units of
$C$ were present only in the first frame.

\paragraph{Wire values.}
Each wire $i$ carries one bit per frame. If the bit is true at the
frame boundary $t$, both slots are activated seven times, at
$t+s_i^{\pm}+jJ$ for $0\le j\le6$. The seven writes for one slot form a
\emph{train}. Consecutive members lie $J_0$ frames apart; member $j$ has
phase $s_i^\pm+j\iota$. A train started at $s$ adds $D(x)\,r^s\Sigma$, that
is
\begin{equation}\label{ctl:eq-train}
   r^sD\bigl(A+r^{R-1}+r^RC\bigr)+r^{s+R}VN .
\end{equation}
The sustained responses have combined into six units at the positions
$s+R+mJ$, $-1\le m\le5$, $m\ne2$, with the signs of $N$, and six more
at distance $\eta$. The fast effects, the marker and the two units of
$C$ occur seven times each.

The other optional writes are at the phases $k_0+c\iota$ for $c$ in
\[
 \mathcal C=\{-14,-13,-12,-9,-8,-4,-3,\,0,\,2,5,6,8,14,16,17,18,19,20,
    22,30,33\}.
\]
No two elements of $\mathcal C$ differ by seven. The \emph{pin $c$
for a frame boundary $\tau$} is the write at
$\tau-R+cJ=(\tau-H+cJ_0L)+k_0+c\iota$. It puts a marker at
$\tau+cJ-1$, the two units of $C$ at $\tau+cJ+\alpha_i$, and the
sustained response $r^{\tau}Vx^cN/D$. The position $\tau+mJ$ is the
\emph{column} $m$ of $\tau$; its phase is $m\iota$. Pin zero is used
once in a segment, for $\tau=E$. Since $N/D=M/D-x^{-1}$, its sustained
response is
\begin{equation}\label{ctl:eq-pinzero}
      r^E\,\frac{VN}{D}=-r^EK\delta-r^{E-J}V
\end{equation}
by \eqref{ctl:eq-K}. Thus pin zero marks $E-1$, restores
$C$ for the next segment and supplies the term $-K\delta$ of
\eqref{ctl:eq-exact}. It also subtracts one at $E-J$ and at $E-J+\eta$,
where the background will be one.

\subsection{Routing the predictions}\label{ctl:routing}

A plan has \emph{events}: the launch removal at $\tau=0$ in a launch
plan, each pulse $(\tau,e)$, and the finish adjustment at $\tau=E$ in
a finish plan. A pulse is \emph{early} if $\tau<72H$ and \emph{late}
otherwise. In \eqref{ctl:eq-exact} each event must contribute
$r^{\tau}VT_0/D$. By \eqref{ctl:eq-K}, $T_0$ is
$-xf$ for the launch (giving $K(1+a)$), $\pm U$ for a pulse (giving
$\pm K$), and $-f(f+g)$ for the finish (giving $-K(1-a)$).
Table~\ref{ctl:tab-route} places the pins of early events after $\tau$ and
those of late events before $\tau$. This keeps the writes within the segment.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}\toprule
Event & Pins $c$ & $T_0$ & Support of $Q$\\\midrule
Launch removal & $2,16,30,5,19,33,8,22,6,20,17,18$ & $-xf$ & $[1,32]$\\
Early positive & $5,6,8,2$ & $U$ & $[0,17]$\\
Early negative & $17,18,14$ & $-U$ & $[0,17]$\\
Late positive & $-8,-9,-12,-13$ & $U$ & $[-15,-2]$\\
Late negative & $-14,-3,-4$ & $-U$ & $[-15,-2]$\\
Finish adjustment & $-9,-12,-3,-4$ & $-f(f+g)$ & $[-15,-2]$\\
\bottomrule\end{tabular}
\caption{Pins for each kind of event.}\label{ctl:tab-route}
\end{table}

\begin{lemma}[Routing]\label{ctl:lem-route}
For each row of Table~\ref{ctl:tab-route} let $W=\sum_cx^c$ over its
pins. There is a Laurent polynomial $Q$ with integer coefficients,
supported in the stated interval, such that
\begin{equation}\label{ctl:eq-route}
              NW=T_0+DQ .
\end{equation}
Group the exponents of a Laurent polynomial by their residues modulo
seven and add the coefficients in each class. For $Q$ the largest and
smallest of the seven totals differ by at most $10$ in the first three
rows and at most $7$ in the others; for $W$ they differ by at most $3$.
\end{lemma}
\begin{proof}
Since $D(0)=1$, we can divide $NW-T_0$ by $D$ in ascending powers of $x$.
Each of the six divisions terminates. For example the second row gives
$Q=-1-x-x^2+3x^3-2x^4+x^5-x^7$. The six identities and bounds are checked in
\lean{MatrixMortality/HeptagonalRelay}{Packet.route} and
\lean{MatrixMortality/HeptagonalRelay}{Packet.footprint}. For $W$ it suffices
to count pins in each residue class.
\end{proof}

By \eqref{ctl:eq-route} the pins of an event at $\tau$ have total
sustained response
\begin{equation}\label{ctl:eq-group}
    r^{\tau}\,\frac{VNW}{D}=r^{\tau}\frac{VT_0}{D}+r^{\tau}VQ .
\end{equation}
The first term gives the required signal. The second contributes the
coefficients of $Q$ in the columns of $\tau$, once on each of two tracks
separated by $\eta$. These coefficients need not be bits. Instead of adding
pins we use trains to replace $Q$ by a polynomial with coefficients in
$\{0,1\}$, without changing its residue modulo $D$.

\begin{lemma}[Storage]\label{ctl:lem-store}
Let $G$ be a Laurent polynomial with integer coefficients whose seven
class totals differ by at most $\nu$, and let $I$ be an interval of
$7\nu$ consecutive integers. There is a Laurent polynomial $B$ with
coefficients in $\{0,1\}$ supported in $I$ such that $B-G=DQ'$ with
$Q'$ a Laurent polynomial with integer coefficients. If $G$ and $B$
are supported in $[c_0,c_1]$ then $Q'$ is supported in $[c_0,c_1-6]$.
\end{lemma}
\begin{proof}
Let $\sigma_k$ be the class totals of $G$ and $\sigma$ their minimum.
The interval $I$ has $\nu$ exponents in each class; give $B$ exactly
$\sigma_k-\sigma$ ones in class $k$. All class totals of $B-G$ equal
$-\sigma$, so $B-G\equiv-\sigma D$ modulo $x^7-1$. As $D$ divides
$x^7-1$, it divides $B-G$. The support of the quotient follows from
its lowest and highest terms.
\end{proof}

Reserve columns $34,\dots,103$ for the first three rows of
Table~\ref{ctl:tab-route} and $-64,\dots,-16$ for the last three. These
intervals contain $70$ and $49$ \emph{storage columns}, respectively. For
each row apply Lemma~\ref{ctl:lem-store} to
$G=Q$ and to $G=\pm W$ with $I$ an initial part of the storage
columns. This gives Laurent polynomials $B_0,B_+,B_-$ supported on the
storage columns, with coefficients in $\{0,1\}$, and quotients satisfying
\begin{equation}\label{ctl:eq-store}
   Q+DQ'=B_0,\qquad W+DQ_+=B_+,\qquad -W+DQ_-=B_- .
\end{equation}
The quotients are supported in $[0,97]$ for the first three rows and
in $[-64,-8]$ for the others. In the first three rows $Q_\pm$
have no exponent below the least pin index; for the launch $Q'$
has no constant term. For each monomial $\pm x^m$ of a quotient, counted with
multiplicity, a separate train supplies $\pm x^mD$ through one tap. By
\eqref{ctl:eq-group} and \eqref{ctl:eq-store}, the
pins of the event and the translates for $Q'$ on both signal tracks
contribute together
\begin{equation}\label{ctl:eq-event}
        r^{\tau}\frac{VT_0}{D}+r^{\tau}VB_0 .
\end{equation}

\subsection{Starting and ending}\label{ctl:challenge}

The first frame must select the short plan or start a long one. Each segment
must activate pin zero exactly once. The two terms of $C$ enforce both
conditions.
The \emph{challenge positions} of a frame are the phases $\alpha_0$
and $\alpha_1$, with background zero at $\alpha_0$ and one at
$\alpha_1$. In the first frame $C$ reduces these digits to $-1,0$. The only
common increment that makes both digits bits is one.

Include in $A$ the two positive taps $r^{\alpha_i-k_0}$. A pin $c$ for
$\tau$ then adds one at each challenge offset in column $c$ of
$\tau-H$, and by effect~(4) of the write it subtracts one at each
challenge offset in column $c$ of $\tau$. Let $\mathsf w_t\in\{0,1\}$
record the activation of pin zero at $t+k_0$. Pin zero adds $\mathsf w_t$ at
both positions in frame $t$ and subtracts it in frame $t+H$. The two negative
contributions beyond the gate give the next segment its term $C$.

Let $\mathsf p_t$ be the bit ``a long plan starts at $t$'' and
$\mathsf e_t$ the bit ``a long plan ends at $t+H$''; the controller of
\S\ref{ctl:controller} produces both. Two trains give a unit at a prescribed
position and an opposite unit seven columns away:
\begin{equation}\label{ctl:eq-impulse}
    (1-x)D=1-x^7,\qquad (x^{-6}-x^{-7})D=1-x^{-7}.
\end{equation}
The first formula uses trains starting at or after the prescribed position,
the second trains starting before it. On each challenge track we add
$\mathsf p_t(1-x^7)$ and $-\mathsf e_t(1-x^{-7})$ in the columns of
$t$. The unwanted units fall in the columns $7$ and $-7$, where the
background is one and zero. Until the gate, the digits at the two challenge
positions of frame $t$ are $u$ and $u+1$, where $u=\mathsf w_t+\mathsf
p_t-\mathsf e_t-[t=0]$. Both are
bits only if
\begin{equation}\label{ctl:eq-challenge}
           \mathsf w_t+\mathsf p_t-\mathsf e_t=[t=0].
\end{equation}
A separate test will enforce $\mathsf p_t+\mathsf e_t\le1$. At $t=0$ no
forecast has been issued, so $\mathsf e_0=0$. Thus $\mathsf w_0+\mathsf
p_0=1$, choosing the short plan or the start of a long one. At later frames
$\mathsf p_t=0$ and
$\mathsf w_t=\mathsf e_t$: no second plan can start, and pin zero fires
precisely when the current plan forecasts its end.

A nonzero pin also fires the two challenge taps and has the two units
of effect~(4). For an event at $\tau$ with pin polynomial $W$ these
put $+W$ on each challenge track in the columns of $\tau-H$ and $-W$
in the columns of $\tau$. The translates for $Q_+$ and $Q_-$ of
\eqref{ctl:eq-store} move both to storage, leaving the bits $B_+$ and
$B_-$.

For an ordinary train the tap gives a positive unit and effect~(4) a negative
unit at the same phase $H$ digits later. No fixed background accommodates
both signs. We use the two slots of the wire to separate them. Add to $A$,
for each wire
$i$ and each challenge offset $\alpha$, the two taps
\begin{equation}\label{ctl:eq-pair}
     -r^{\alpha-k_0+\Delta_i},\qquad +r^{R+\alpha-\Delta_i}.
\end{equation}
The first, fired by a member at $s_i^-$, cancels the positive unit of
the corresponding member at $s_i^+$; the second, fired at $s_i^+$,
cancels the negative unit of the member at $s_i^-$. Both delays are
positive and less than $R$, since $\alpha<\Delta_i$. For each pair of
corresponding members the challenge taps, effect~(4) and
\eqref{ctl:eq-pair} add up to
\begin{equation}\label{ctl:eq-pairsum}
  r^{\alpha-k_0}\bigl(r^{s_i^-}-r^{s_i^++H}
     -r^{2s_i^+-s_i^-}+r^{2s_i^--s_i^++H}\bigr),
\end{equation}
four units at four different phases, each of a fixed sign.

\subsection{The controller}\label{ctl:controller}

\paragraph{Records.}
Let $P$ be a long plan and $t_c=L\lfloor(E-6.72H)/L\rfloor$ its
\emph{cutoff}. At each frame boundary $0\le t\le t_c$ the \emph{record}
specifies the type of $P$, the elapsed time $t$ if $t\le110H$, and the
remaining time $E-t$ if $E-t\le300H$. For each event at $\tau$ with
$-110H\le\tau-t\le300H$ it also specifies the displacement $\tau-t$, the sign
and the classification as early or late.
There are finitely many records. The last record of a plan is
recognizable, since $E-t_c<300H$. A bounded window of labels and a clock
counting up to $400H$ determine the record. Thus the sequences of records for
plans in $\mathcal P$ form a nonempty regular language. Choose a
deterministic automaton $\mathcal G$ for this language, with edges labelled
by records. Take the initial vertex $v_0$ to have no incoming edge and retain
only vertices on accepting paths. Each plan in $\mathcal P$ determines a
unique accepting path, with one edge per frame from $0$ to $t_c$. No record
can follow a last record, so final vertices have no outgoing edges. The
restriction to vertices on accepting paths is essential to
Lemma~\ref{lem:control}(b): \emph{every path from $v_0$ extends to an
accepting path.} A path of $n\ge1$ edges from $v_0$ determines the type and
all events through time $(n-1)L+300H$. An accepting path determines the
entire plan.

\paragraph{Deliveries.}
A \emph{delivery} supplies one translate $\pm x^mD$ on a
\emph{track}, in the columns of an \emph{anchor} $\tau$, a frame
boundary defined by the plan. A track is one of the offsets
$0,\eta$ (the \emph{signal tracks}), $\alpha_0,\alpha_1$ (the
challenge tracks) or a private phase. The translate occupies the
positions $\tau+\varepsilon+(m+j)J$, $0\le j\le6$, where $\varepsilon$
is the track. Each delivery has its own wire $i$ and one tap
\begin{equation}\label{ctl:eq-deliv}
       \pm r^{\,nL+\varepsilon+m\iota-s_i^-},
\end{equation}
where the \emph{class} $n$ is $0$, or an integer $n_{\mathrm e}$ with
$|n_{\mathrm e}-0.4h|\le\frac12$, or an integer $n_{\mathrm l}$ with
$|n_{\mathrm l}-1.98h|\le\frac12$; the last two give delays within
$2L$ of $0.2H$ and $0.99H$. The wire is true at $t$ exactly when
$\tau=t+nL-mJ_0L$ is an anchor. Its train from $s_i^-$ then fires the
tap at $t+s_i^-+jJ$, which lands on
$t+nL+\varepsilon+m\iota+jJ=\tau+\varepsilon+(m+j)J$. The deliveries
are listed in Table~\ref{ctl:tab-deliv}; a quotient such as $Q'$
stands for one delivery for each of its monomials, counted with
multiplicity.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}\toprule
Purpose & Tracks & Anchor & Translates & Class\\\midrule
Signal correction & $0$, $\eta$ & event $\tau$ & $Q'$ &
   $n_{\mathrm e}$ or $n_{\mathrm l}$\\
Challenge correction & $\alpha_0$, $\alpha_1$ & $\tau-H$; $\tau$ &
   $Q_+$; $Q_-$ & $n_{\mathrm e}$ or $n_{\mathrm l}$\\
Start impulse & $\alpha_0$, $\alpha_1$ & start of the plan &
   $+D$, $-xD$ & $0$\\
End impulse & $\alpha_0$, $\alpha_1$ & $E-H$ &
   $-x^{-6}D$, $+x^{-7}D$ & $n_{\mathrm l}$\\
Forecast of a pin $c>0$ & $b_c$, $b_c'$ & frame of the pin &
   $-D$, $+xD$ & $n_{\mathrm e}$\\
Forecast of a pin $c<0$ & $b_c$, $b_c'$ & frame of the pin &
   $-x^{-6}D$, $+x^{-7}D$ & $n_{\mathrm l}$\\
Exclusion & $b_*$ & start; $E-H$ &
   $D-xD$; $x^{-6}D-x^{-7}D$ & $0$; $n_{\mathrm l}$\\
\bottomrule\end{tabular}
\caption{Deliveries. Corrections of the launch and of early pulses
have class $n_{\mathrm e}$; those of late pulses and of the finish
have class $n_{\mathrm l}$.}\label{ctl:tab-deliv}
\end{table}

For a delivery to a challenge track $\alpha$, the tap also fires on the
partner slot $s_i^+$. Its phase then coincides with that of a pair tap
\eqref{ctl:eq-pair} firing on a pin (case (F4) of
Lemma~\ref{ctl:lem-generic}). To cancel this contribution, give the delivery
an \emph{auxiliary} wire $i'$ carrying the same bit,
with the tap
\begin{equation}\label{ctl:eq-aux}
   \mp r^{\,nL+\alpha+m\iota+\Delta_i-s_{i'}^+}
\end{equation}
of the opposite sign. Fired at $s_{i'}^+$ it lands exactly where
\eqref{ctl:eq-deliv} lands when fired at $s_i^+$.

\paragraph{Wires and writes.}
Assign one wire to each edge of $\mathcal G$, each delivery and each
auxiliary. Add finitely many \emph{copies} so that no test uses the same slot
twice. The \emph{rule} of a wire is a set of edges of $\mathcal G$. For an
edge wire the rule is its singleton edge set. For a delivery wire it consists
of the edges whose records show an anchor at displacement $nL-mJ_0L$. An
auxiliary has the rule of its delivery and a copy that of its original. For
the start of the plan as anchor, the rule of the
delivery $+D$ is the set of edges leaving $v_0$. All displacements
needed are in the range of a record (Lemma~\ref{ctl:lem-timing}).

\begin{definition}\label{ctl:def-control}
For a long plan $P$, the set $S(P)$ consists of the following
positions.
\begin{enumerate}
\item The frame boundaries $L,2L,\dots,E$.
\item For each wire $i$ and each frame boundary $t\le t_c$ such that
  the edge of the path of $P$ at $t$ lies in the rule of $i$: the
  fourteen positions $t+s_i^{\pm}+jJ$, $0\le j\le6$.
\item For each event of $P$ at $\tau$ and each pin $c$ in its row of
  Table~\ref{ctl:tab-route}: the position $\tau-R+cJ$.
\item The position $E-R$ of pin zero.
\end{enumerate}
For the short plan, $S(P)=\{k_0,L,2L,\dots,H\}$.
\end{definition}

\paragraph{Tests.}
A \emph{zero test} has two private phases $b,b'$, with background zero
at $b$ and one at $b'$, and a list of signed terms from distinct
sources. A term is a slot $s$ with a lag of $0$ or $L$, realized by
the taps $\pm r^{b-s+\mathrm{lag}}$ and $\pm r^{b'-s+\mathrm{lag}}$;
or a pin $c$, realized by $+r^{b-k_0-c\iota}$ and its analogue for
$b'$; or a delivery to $b$ and to $b'$. Let $u$ be the signed sum in frame
$t$, evaluating lagged terms at $t-L$. The two phases hold $u,u+1$, both bits
precisely when $u=0$. An \emph{at-most-one test} has one private phase with
background zero and positive terms. Apply (Q1) and (Q2) to every wire. In
(Q3)--(Q5) use the first slots as sources.
\begin{enumerate}
\item[(Q1)] \emph{Pair.} The zero test with taps $r^{b-s_i^-}$ and
  $-r^{b-s_i^+}$.
\item[(Q2)] \emph{Train.} The zero test with taps $r^{b-s_i^--\iota}$
  and $-r^{b-s_i^++J_0L}$.
\item[(Q3)] \emph{One edge.} The sum of all edge wires is at most one.
\item[(Q4)] \emph{Flow.} For each vertex $v$ other than $v_0$ and the
  final vertices: the edges leaving $v$, minus the edges entering $v$
  with lag $L$, sum to zero. An edge from $v$ to itself is represented
  by a copy in one of its two roles.
\item[(Q5)] \emph{Rules.} The value of each non-edge wire equals the sum of
the edge wires in its rule.
\item[(Q6)] \emph{Pins.} For each $c\ne0$ in $\mathcal C$: the pin
  $c$ minus its forecast, delivered as in Table~\ref{ctl:tab-deliv},
  is zero.
\item[(Q7)] \emph{Exclusion.} The at-most-one test
  $\mathsf p_t+\mathsf e_t\le1$ at $b_*$, delivered as in
  Table~\ref{ctl:tab-deliv}.
\end{enumerate}
In terms of wires, $\mathsf p_t$ is the sum of the edges leaving
$v_0$, and $\mathsf e_t$ is the bit of the wires of the end impulse
that reaches column zero of $t$.

A tap fires on every member of a train. Thus (Q1), (Q3)--(Q5)
repeat at offsets $m\iota$, $0\le m\le6$, with unchanged
backgrounds. Only (Q2) compares different members.
For a wire $i$ let $u_j^\pm(t)$ be the bit recording a write at
$t+s_i^\pm+j\iota$, zero before frame zero. The following sums land
at $b+m\iota$ and $b'+m\iota$ in frame $t$:
\[
\begin{array}{cccl}
 &m&\text{sum}&\text{backgrounds}\\ \hline
 \text{(Q1)}&0,\ldots,6&u_m^-(t)-u_m^+(t)&0,1\\
 \text{(Q2)}&0,\ldots,5&u_{m+1}^-(t)-u_m^+(t-J_0L)&0,1\\
            &-1&u_0^-(t)&0,0\\
            &6&-u_6^+(t-J_0L)&1,1
\end{array}
\]
The first two sums must vanish. Hence the two slots agree member
by member, and each later member repeats its predecessor after
exactly $J$ digits. The last two rows allow either bit.

The tests (Q6) and (Q7) are not repeated. Their private phases are
tracks, and the value tested is column zero of an impulse
\eqref{ctl:eq-impulse}. On the tracks $b_c$, $b_c'$ of (Q6) the other
columns hold the cancelling middle of the impulse, its stray unit
$+1$ in column $7$ or $-7$, and, in column $c'-c$, the unit of the pin
tap fired at another pin $c'$. Since no two pin indices differ by seven,
these units never coincide. Both tracks have background zero outside column
zero. On the track $b_*$ of (Q7) the stray units are
negative, in the columns $\pm7$, which have background one.

\subsection{The layout}\label{ctl:layout}

Every write contributes every term of $\Sigma$. We must classify coincidences
between these terms and bound their positions. Since a single write has an
infinite response, we first group the writes. In $S(P)$ the optional writes
form complete trains, groups of pins for events, and pin zero. By
\eqref{ctl:eq-train},
\eqref{ctl:eq-event} and \eqref{ctl:eq-pinzero}, after corrections we have
twelve units $r^{s+R}VN$ for each train; bits on the signal tracks for
each event; and two units and a multiple of $K$ for pin zero.
At an optional write (a train member at a slot $z$, or a pin), count each tap
of $A$, each marker and each unit of $C$ as a \emph{response}. For a train,
also count each unit of the reduced sustained response and assign it to the
slot. Count each marker at the position immediately after it.

The phase of a response is the phase of the write plus the delay, modulo $L$.
For example, a delivery
tap~\eqref{ctl:eq-deliv} fired at $z+j\iota$ lands at
\[
           (\varepsilon+z-s_i^-)+(m+j)\iota \pmod L .
\]
The first parenthesis is the \emph{formal phase}; the integer $m+j$
is its \emph{column}. In general, discard multiples of $L$ and take the
coefficient of $\iota$ as the column. The remaining linear combination of
$\eta,k_0,\alpha_0,\alpha_1$, the slots $s_i^\pm$ and the private phases $b$
is the formal phase. We compare formal phases before assigning values to the
offsets. All columns lie between
$-150$ and $150$. Table~\ref{ctl:tab-taps} lists the formal phases.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llll@{}}\toprule
Term & (Sign, delay) & At a slot $z$ & At a pin\\\midrule
Challenge & $(+,\alpha-k_0)$ & $\alpha+z-k_0$ & $\alpha$\\
Pair, wire $i$ & $(-,\alpha-k_0+\Delta_i)$, $(+,R+\alpha-\Delta_i)$
   & $\alpha-k_0\pm\Delta_i+z$ & $\alpha\pm\Delta_i$\\
Test from $s$ & $(\pm,b-s)$, $(-,b-s+L)$ & $b+z-s$ & $b+k_0-s$\\
Train test & $(+,b-s_i^--\iota)$, $(-,b-s_i^++J_0L)$ &
   $b+z-s_i^{\mp}$ & $b+k_0-s_i^{\mp}$\\
Pin test & $(+,b_c-k_0-c\iota)$ & $b_c+z-k_0$ & $b_c$\\
Delivery & $(\pm,nL+\varepsilon+m\iota-s_i^-)$ &
   $\varepsilon+z-s_i^-$ & $\varepsilon+k_0-s_i^-$\\
Auxiliary & $(\mp,nL+\alpha+m\iota+\Delta_i-s_{i'}^+)$ &
   $\alpha+z+\Delta_i-s_{i'}^+$ & same, $z=k_0$\\\midrule
Marker & $(+,R-1)$ & $z-k_0$ & $0$\\
Unit of $C$ & $(-,R+\alpha)$ & $\alpha+z-k_0$ & $\alpha$\\
Sustained & $R+mJ$,\ \ $R+mJ+\eta$ & $z-k_0$,\ \ $z-k_0+\eta$ &
   $0$,\ \ $\eta$\\
\bottomrule\end{tabular}
\caption{Terms of $\Sigma$ after $1+r+\dots+r^{19}$, with
$\alpha\in\{\alpha_0,\alpha_1\}$. The first seven rows are the taps
of $A$. A marker lies one digit before the stated phase. The last
row gives delays only; the coefficients come from $N/D$, or from
$N$ for a whole train.}
\label{ctl:tab-taps}
\end{table}

\begin{lemma}[Formal phases]\label{ctl:lem-generic}
Except in the cases below, two responses with the same formal phase come from
the same term of $\Sigma$ and arise either at the same slot or both at pins.
\begin{enumerate}
\item[(F1)] Both lie on a track or on a test phase:
 the formal phase is $0$, $\eta$, $\alpha_0$, $\alpha_1$ or a private
 phase $b$.
\item[(F2)] The markers and reduced sustained units of trains of
 one slot $z$ at phase $z-k_0$, or the shifted units at
 $z-k_0+\eta$.
\item[(F3)] At $\alpha-k_0+z$: the challenge tap and the unit of $C$
 fired at $z$, and the pair tap of the wire of $z$ fired at the other
 slot of that wire.
\item[(F4)] At $\alpha+\Delta_i$, for a delivery from wire $i$ to the
 challenge track $\alpha$: the pair tap $-r^{\alpha-k_0+\Delta_i}$
 fired at a pin, the delivery tap fired at $s_i^+$, and its auxiliary
 tap fired at $s_{i'}^+$.
\end{enumerate}
No response has the formal phase of a slot or of $k_0$. Every
response with formal phase $0$, $\eta$, $z-k_0$ or $z-k_0+\eta$ is a
marker, a sustained unit, or a delivery of class $n_{\mathrm e}$ or
$n_{\mathrm l}$.
\end{lemma}
\begin{proof}
Compare the last two columns of Table~\ref{ctl:tab-taps} after cancellation.
Equal phases must have the same private, challenge and $\eta$ symbols, the
same coefficient of $k_0$, and the same signed slot symbols.

\emph{With a private symbol $b$.} The terms with this symbol are the
terms of one test, from distinct slots, or the deliveries of an
impulse to $b$, from distinct wires. If $b+z-s=b+z'-s'$ then either
$z=s$ and $z'=s'$, which is~(F1), or $(z,s)=(z',s')$. The phases with
$\pm k_0$ determine their term and slot in the same way.

\emph{No private symbol, coefficient $-1$ of $k_0$.} These are the
challenge, pair, marker, unit of $C$ and sustained rows at a slot. The
negative pair tap of wire $i$ at $z=s_i^-$ gives $\alpha-k_0+s_i^+$,
and the positive one at $z=s_i^+$ gives $\alpha-k_0+s_i^-$; this
is~(F3). Otherwise a pair tap has slot symbols $s_i^+-s_i^-+z$ or
$s_i^--s_i^++z$ without cancellation; the negative symbol tells the
sign of the tap and the wire, and then $z$. Such a phase differs from
$\alpha+z-k_0$, which has no negative slot symbol. The rows without
a challenge symbol give~(F2).

\emph{No private symbol, coefficient $0$ of $k_0$.} At a pin the
challenge, marker, unit of $C$ and sustained rows are on tracks, and a
pair tap gives $\alpha\pm\Delta_i$. A delivery at $z\ne s_i^-$ gives
$\varepsilon+z-s_i^-$, whose negative symbol is the first slot of a
delivery wire and so determines the tap; at $z=s_i^-$ it is on its
track. An equality $\varepsilon+z-s_i^-=\alpha\pm\Delta_j$ forces
$\varepsilon=\alpha$, the upper sign, $j=i$ and $z=s_i^+$: the first
two members of~(F4). An auxiliary tap at $z=s_{i'}^+$ gives
$\alpha+\Delta_i$, completing~(F4). At $z=s_i^-$ it gives
$\alpha+s_i^+-s_{i'}^+$, with a negative second slot of a wire that
makes no delivery. This cannot equal $\alpha\pm\Delta_j$, where the two slots
belong to one wire. Nor can it be a delivery phase, whose negative symbol is
a first slot. At any other $z$ it has the two negative symbols
$s_i^-$ and $s_{i'}^+$, which occur together in no other term.

\emph{Coefficient $+1$ of $k_0$.} The delivery and auxiliary rows at a
pin are determined by their negative symbols.

Finally, every formal phase outside~(F1) contains a challenge or
private symbol, or $-k_0$, or a negative slot symbol; so it is not a
slot or $k_0$. For the last assertion, note that Table~\ref{ctl:tab-deliv}
has no delivery of class~$0$ to a signal
track.
\end{proof}

A \emph{field} consists of the formal phase of a response and a column
$-150\le m\le150$. Its phase is the value of the formal phase plus $m\iota$,
reduced modulo $L$. The finite list of fields is independent of the offsets.
We shall choose the offsets so that distinct fields have distinct phases. Two
responses at the same position then have the same field.
Outside (F1)--(F4) the term of $\Sigma$ is therefore the same. For a tap,
marker or unit of $C$, the position and the delay determine the write, hence
the train member or pin. Such a position receives at most one unit, of known
sign. Call such a field \emph{simple}; the units that
survive in (F3) and (F4) are simple in the same sense. In (F2) a column
specifies a unique
coefficient of $N$. In columns $2$ and $6$ of $z-k_0$ a marker of a
train is followed by no unit.

\begin{lemma}[Choice of offsets]\label{ctl:lem-offsets}
One can choose an integer $L>10^5$ and integer values of all offsets in
the intervals of Figure~\ref{ctl:fig-frame}, with
$0<\iota<10^{-5}L$, such that the following phases are pairwise more
than $200$ digits apart modulo $L$: the frame boundary; the sites
$s_i^{\pm}+j\iota$ and $k_0+c\iota$ of the optional writes; and the
fields other than the frame boundary itself, which is the field with
formal phase and column zero. A marker counts with the field or frame
boundary immediately following it.
\end{lemma}
\begin{proof}
Regard the offsets divided by $L$ as real variables in the indicated open
intervals. Distinct fields are distinct integer combinations
of the unknowns, and by Lemma~\ref{ctl:lem-generic} none is a site. Each
forbidden coincidence thus equates distinct integer linear forms modulo one.
On this bounded domain it cuts out finitely many proper affine hyperplanes.
Choose a rational point off all of them. The
finitely many differences are then nonzero rationals modulo one. Let
$L$ be a multiple of a common denominator so large that every
difference exceeds $200/L$.
\end{proof}

Enumeration finds both the point and $L$ from $\mathcal P$ and $h$,
independently of $N_0$ and $p$. In particular every tap has delay greater
than $200$:
the least delays are near $0.09L$.

\begin{lemma}[Timing]\label{ctl:lem-timing}
Let $P$ be a long plan with cutoff $t_c$.
\begin{enumerate}
\item For a delivery of class $n$ and column $m$ at anchor $\tau$, the frame
$t=\tau-nL+mJ_0L$ of its wire lies in $[0,t_c]$. The event defining the
anchor occurs in $[t-110H,t+300H]$.
\item All taps have positive delay less than $R$. Those of delay less
 than $L$ are the challenge taps, the negative pair taps, the test
 terms without lag, the first tap of each train test, the pin tests,
 and the deliveries and auxiliaries of class $0$.
\item Every position of $S(P)$ is nonnegative. All fast effects,
 markers and units of $C$ of the optional writes of $S(P)$, and the
 reduced sustained responses of all trains, lie before $E$; the only
 exception is the pair of units of pin zero at $E+\alpha_i$. For
 each event, the interval spanned by its pin, correction and storage
 columns on each signal or challenge track lies in $[0,E)$.
\item A marker, a sustained unit, and a delivery to a signal track
 have delay at least $3L$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use $L\le10^{-5}H$, $0.94998H<J_0L$, $J<0.95001H$ and
$1.862H<\Lambda<1.863H$.

(1) In class $n_{\mathrm e}$ the anchor is $\tau$ or $\tau-H$ for
the launch or an early pulse, or the frame $\tau-H+cJ_0L$ of a
positive pin. For an early pulse we have $\tau\ge\Lambda$ and $m\ge0$. For
the launch, the signal correction has $m\ge1$ and the challenge corrections
have $m\ge2$. Every positive pin has $c\ge2$. So the frame of the wire is at
least $\min(\Lambda,\,2J_0L-H,\,J_0L)-n_{\mathrm e}L>0$. It is at
most $72H+97J_0L<165H\le t_c$, as $E\ge180H$. In class $0$ the frames
are $0$ and $J_0L$. In class $n_{\mathrm l}$ corrections have
$72H\le\tau\le E+\Lambda$ and $-64\le m\le-8$, so the frame lies
between $72H-H-64J-0.9901H>9H$ and
\[
   E+1.863H-8\cdot0.94998H-0.9899H<E-6.726H<t_c .
\]
The end impulse, the negative pin forecasts and the exclusion use columns
$-6,-7$ at anchors between $72H-H-14J$ and $E-H$. Their wire frames satisfy
the same bounds. In all cases the event is at most
$n_{\mathrm l}L+64J+H+15J<82H$ later and at most $98J+H<95H$ earlier
than the frame of the wire.

(2) The challenge tap has delay near $0.1L$, the negative pair tap
near $0.53L$, and the positive pair tap $R+\alpha-\Delta_i<R$. The test
delays are less than $L$ without a lag and less than $2L$ with a one-frame
lag. The second tap of (Q2) has delay less than $J_0L+L$. A delivery has
delay between
$nL-0.06L$ and $nL+L$, hence less than $0.9901H+2L<R$, and at least
$0.19L$ in class $0$, where the track is a challenge offset or $b_*$.
An auxiliary differs from its delivery by less than $0.005L$.

(3) The last member of a train is written before $t_c+0.48L+6J$. Its
latest effects are the unit of $C$ and the positive pair tap, at most
$R+0.26L$ later, hence before
$E-6.72H+6\cdot0.95001H+H+L<E-0.019H$; the polynomial $r^{s+R}VN$
ends earlier. A pin $c$ for $\tau$ is written at $\tau-R+cJ$; its fast
effects end before $\tau+cJ$ by~(2), and its marker and units of $C$
lie at or before $\tau+cJ+\alpha_1$. For the launch and early pulses, $2\le
c\le33$ and $\tau<72H$. The pin is written no earlier than $2J-R>0$. The
columns begin at $\tau$ or at column $2$ of $\tau-H$. All contributions
through column $103$ precede $72H+103J+L<E$. For late
pulses and the finish $-14\le c\le-3$ and $72H\le\tau\le E+\Lambda$:
pins and columns lie between $72H-H-64J>0$ and
$E+\Lambda-2J+L<E$, the term $L$ allowing for the offset of the
track. For pin zero, $A$ has degree less than $R$.

(4) The marker has delay $R-1$, the sustained response at least
$R-J>0.049H>3L$, and a delivery to a signal track at least
$n_{\mathrm e}L-L>0.19H$.
\end{proof}

The cutoff in (3) ensures that the controller leaves no terms beyond the gate
except the two units of $C$ supplied by pin zero.

\subsection{Completeness}\label{ctl:exact}

Table~\ref{ctl:tab-bg} fixes the background $E_0$ at each field. For
completeness we need only these values, the initial digits $0,1$, and zeros
at $L-1$ and immediately before each optional write site.
Section~\ref{ctl:guards} specifies the neighbouring digits and fills all
unused positions with ones.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}\toprule
Field & Background\\\midrule
Signal tracks: columns $0$ and $1$ & $0$ on track $0$,\ \ $1$ on track $\eta$\\
\phantom{Signal tracks:} column $-1$ & $1$\\
\phantom{Signal tracks:} other columns & $0$\\
Challenge tracks: column $0$ & $0$ on $\alpha_0$,\ \ $1$ on $\alpha_1$\\
\phantom{Challenge tracks:} column $7$ & $1$\\
\phantom{Challenge tracks:} other columns & $0$\\
Phases of (Q1)--(Q5), with their shifts & as stated in \S\ref{ctl:controller}\\
Tracks $b_c$, $b_c'$: column $0$ & $0$ on $b_c$,\ \ $1$ on $b_c'$\\
\phantom{Tracks $b_c$, $b_c'$:} other columns & $0$\\
Track $b_*$: columns $\pm7$ & $1$\\
\phantom{Track $b_*$:} other columns & $0$\\
Markers & $0$\\
Columns $2$ and $6$ after a train marker & $1$\\
Simple field & $0$ for a positive unit, $1$ for a negative one\\
\bottomrule\end{tabular}
\caption{The background at the fields. The frame boundary is column
$0$ of track $0$. The simple fields include those of the trains: the
reduced sustained response with the signs of $N$, the four units of
\eqref{ctl:eq-pairsum}, and the pair tap that remains in
\textup{(F4)}.}\label{ctl:tab-bg}
\end{table}

\begin{proposition}[Segment identity]\label{ctl:prop-exact}
Let $P$ be the short plan or a plan in $\mathcal P$, and $z$ a
rational. Then \eqref{ctl:eq-exact} holds, where $B_P$ is a polynomial
in $r$ of degree less than $E$ with coefficients in $\{0,1\}$,
independent of $z$. Its coefficient at $E-1$ is one, and its
coefficient at $s-1$ is zero for every other $s\in S(P)$.
\end{proposition}
\begin{proof}
Group the terms on the left of~\eqref{ctl:eq-exact} as follows.

\emph{Origin and compulsory writes.} By \eqref{ctl:eq-periodic} with
$n=E/L$ they give $E_0(1+r^L+\dots+r^{E-L})+C+r^E(Y-C)$: the
background in each of the $E/L$ frames, the initial $C$, and a fresh
origin at $E$ without its $C$.

\emph{Pin zero.} By \eqref{ctl:eq-Sigma} and \eqref{ctl:eq-pinzero},
$r^{E-R}\Sigma=r^{E-R}A+r^{E-1}+r^EC-r^EK\delta-r^{E-J}V$.

\emph{Events.} For an event at $\tau$ with pin polynomial $W$, the
pins give
$r^{\tau-R}W\!A+r^{\tau}W(r^{-1}+C)+r^{\tau}VNW/D$, and the signal
corrections give $r^{\tau}VDQ'$. By \eqref{ctl:eq-event} the last two
terms are $r^{\tau}VT_0/D+r^{\tau}VB_0$. Summed over the events, the
terms $r^{\tau}VT_0/D$ are $K\Pi$, by \eqref{ctl:eq-K} and the
definition of $\Pi$.

Subtracting $r^E(Y-K\delta)-K(z-\Pi)$ from the left side
of~\eqref{ctl:eq-exact} leaves a polynomial $B_P$. Its terms are the
background $E_0(1+r^L+\dots+r^{E-L})$, the initial $C$, and
\begin{itemize}
\item $r^{E-R}A+r^{E-1}-r^{E-J}V$ from pin zero;
\item $r^{\tau-R}W\!A+r^{\tau}W(r^{-1}+C)+r^{\tau}VB_0$ from each event;
\item the terms of the trains in~\eqref{ctl:eq-train} other than the signal
corrections already counted.
\end{itemize} By Lemma~\ref{ctl:lem-timing}(3) all these terms have
exponents in $[0,E)$. The background makes each simple field a bit, so by
Lemma~\ref{ctl:lem-generic} it suffices to check (F1)--(F4).

\emph{Signal tracks.} Distinct events have distinct anchors, so
the storage bits $r^\tau VB_0$ do not overlap. Their background is
zero. The term $-r^{E-J}V$ falls in column $-1$ of $E$ on background
one. Columns $0$ and $1$ are unchanged. Each pin marks the digit
before its column, pin zero marking $E-1$.

\emph{Challenge tracks.} On track $\alpha$ the initial $C$ contributes
$-r^\alpha$. Pin zero contributes $r^{E-H+\alpha}$. Each event contributes
$r^{\tau-H+\alpha}W-r^{\tau+\alpha}W$. After the challenge corrections this
becomes $r^{\tau-H+\alpha}B_++r^{\tau+\alpha}B_-$ by~\eqref{ctl:eq-store}. A
long plan also contributes the start and end impulses $r^{\alpha}(1-x^7)$ and
$-r^{E-H+\alpha}(1-x^{-7})$. The anchors $\tau-H$ and $\tau$ of all
events are distinct frame boundaries: pulses are at least
$\Lambda>H$ apart, the launch has no pulse before $E+\Lambda$, and
the finish adjustment is one frame after the last pulse. So the
storage bits do not collide. In column zero of frame $0$ the total is
$-1+1=0$. The positive unit comes from the start impulse for a long plan and
from pin zero for the short plan, where $E-H=0$. In column zero of frame
$E-H$ of a
long plan it is $1-1=0$. The stray units $-1,+1$ fall in column $7$ of frame
$0$ and column $-7$ of frame $E-H$, on backgrounds one and zero,
respectively. Storage avoids columns $0,\pm7$.

\emph{Private tracks.} In $S(P)$ the two trains of a wire agree
and their members are $J$ apart, giving (Q1) and (Q2). The path
uses one edge per frame through $t_c$ and none afterwards, giving
(Q3) and (Q4). The rules (Q5) hold by definition. Each pin is
written when forecast, giving (Q6). A start requires $t=0$ and
$E>H$, giving (Q7). The repeated tests hold at every prescribed shift. Both
trains of an impulse are present or both absent,
so its only stray unit is seven columns away. In (Q6) column
$c'-c$ for $c'\ne c$ holds just the bit of pin $c'$.

\emph{The cases \textup{(F2)--(F4)}.} In (F2) the markers of a train
are one digit before the columns $0,\dots,6$ of its reduced sustained
response, which is a single unit of fixed sign in each of the columns
$-1,\dots,5$ except $2$. Its translate by $\eta$ has the same coefficients
and no markers. Trains of one slot started in different frames
occupy different positions. In (F3) pair each member with its partner
in the other slot of the same wire and frame. By
\eqref{ctl:eq-pairsum} the surviving response at each field has a fixed sign. In (F4) the auxiliary wire carries the bit of the
delivery wire, so its tap cancels the response of the delivery tap at
$s_i^+$ member by member. This leaves the pair tap fired at a pin.

Finally, the positions $s-1$ for optional writes $s$ receive nothing
by Lemma~\ref{ctl:lem-offsets} and have background zero. The phase
$L-1$ receives only the marker of pin zero, at $E-1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:control}(a)]
Read $B_P$, writing at $S(P)$ and taking the gate at $E$. By
Proposition~\ref{ctl:prop-exact} each write follows a zero and the
gate follows a one. By \eqref{ctl:eq-tail} and \eqref{ctl:eq-exact}
the gate parameter is $z_*$. Apply Lemma~\ref{lem:parse}(a)
backwards along this run.
\end{proof}

\subsection{Excluding misplaced writes}\label{ctl:guards}

A misplaced write raises twenty consecutive digits by one. We show that the
reader must encounter a non-bit before the first delayed effect of that
write, more than two hundred digits later.

Complete the background $E_0$ by putting ones at all spare
positions. In the following patterns $v$ is the background from
Table~\ref{ctl:tab-bg}. The underlined digit determines whether the reader
may write or take a gate.
\[
\begin{array}{rl}
\text{end and start of adjacent frames}&
  1,\;1,\;1,\;\underline{0}\mid 0,\;1,\;
       \underbrace{0,\ldots,0}_{18},\;1\\[5pt]
\text{optional site }\sigma&
  \underline{0},\;\underbrace{0,\ldots,0}_{20},\;1\\[5pt]
\text{field without a marker}&0,\;v,\;1\\
\text{field with a marker}&0,\;0,\;v,\;1
\end{array}
\]
The first underlined zero is the marker at the end of a frame.
The second is at $\sigma-1$. The last two rows apply away from
the frame boundary. All patterns are disjoint by
Lemma~\ref{ctl:lem-offsets}.
Call the zero before a field or a marker a \emph{guard}. A write on the guard
may correct a negative field, but it also raises the following one to two.

\paragraph{Reading up to a boundary.}
At position $n$ a suffix of the given word witnesses that $F^m\mathcal
H(\vartheta_n)$ is live, with $m=6$ at $n=0$ and $m=0$ thereafter. To pass to
a proper suffix we verify the hypotheses of Lemma~\ref{lem:parse} at each
step.

Fix a reference plan $P$. For a boundary $t\le E$, pause before digit
$\max(0,t-4)$, the first whose five-digit window contains $t$. Suppose that
below $t$ the writes already
made are exactly those of $S(P)$. Assume the data hypothesis of
Lemma~\ref{lem:control}(b) at $t$, and write $z=\widehat z+r^{t+L}u$,
$u\in\mathfrak B$, where
\[
 \widehat z=
 \begin{cases}
   \Pi_t+r^t(e+e'r^\iota), & t<E,\\
   \Pi+r^E e, & t=E .
 \end{cases}
\]
This formula specifies the series for $\widehat z$, not merely its value. With $S$
the writes already made, form
\[
                    D_S=Y+\sum_{s\in S}r^s\Sigma-K\widehat z .
\]
Assume that every bit already read agrees with the corresponding coefficient
of $D_S$. This holds vacuously at the start. We shall verify it whenever we
change reference plans. At position $n$ the
tail identity~\eqref{ctl:eq-tail} then gives
\[
 \vartheta_n=\sum_{i\ge n}\bigl([r^i]D_S\bigr)r^{i-n}-r^{t+L-n}Ku .
\]
Increment $n$ after each read and update $S$ at each write. A write leaves
all earlier coefficients unchanged.

\paragraph{Five digits suffice.}
For $\max(0,t-4)\le n\le t+L-5$, the last term affects none of
the five digits. We need bounds $D_{\max},Y_{\max}$ on these digits and the
tail in~\eqref{par:eq-five}, independent of the length of the preceding run.
Apply the segment
identity~\eqref{ctl:eq-exact} with datum $\Pi$:
\[
 D_S=B_P+r^E(Y-K\delta)+K(\Pi-\widehat z)
                 +\sum_{s\ge t-4}\epsilon_s r^s\Sigma ,
 \qquad \epsilon_s=[s\in S]-[s\in S(P)] .
\]
All writes before $t-4$ agree with the reference plan and hence cancel.
In $\Pi-\widehat z$ there are at most two terms for the discrepancy
at $t$, later pulses at distinct positions and possibly the finish
adjustment. Apart from $B_P$, every term on the right starts no
earlier than $t-4$. At most $L+4$ indices $s<n+5$ have $\epsilon_s\ne0$. It
suffices to bound the first $L+4$ coefficients of fixed rational functions
and the corresponding remainders. These are bounded for $|r|$ sufficiently
small,
and integral at $p$, since the denominators have constant term one.
After division by $r^{n+5}$ the later terms are bounded by geometric
sums for $|r|\le1/2$. The bounds do not depend on whether the writes in the
current frame are correct.

\paragraph{The boundary.}
We verify the sign conditions of Lemma~\ref{lem:parse} at each step. The
reader can read only bits. It may write after a zero or take a gate after a
one followed by $-1$ or $-3$. In all other cases it can only read.

For $t>0$ there are three ones before the marker $\mu$ at $t-1$.
The writes below $t$ agree with $S(P)$, so by
Proposition~\ref{ctl:prop-exact} the marker is one just when
$t=E$. Before the write at $t$, the
pattern from $t$ on is
\[
        -1-e,\quad 0,\quad
        \underbrace{-1,\ldots,-1}_{18},\quad 1 .
\]
The reference plan includes a write at $t$; its twenty ones have yet to be
added. The discrepancy contributes $-e$
at $t$, since $K$ starts with $1+r^\eta$.
At the end $t=E$ the same pattern follows directly from
$Y-K(\delta+e)-\Sigma$. The window bound still applies if the
reader goes past $E$; we use only the digits through $E+24$.
In particular every negative is followed by a digit at least $-1$,
and $1,-2$ can occur only at the marker, followed by zero.

If the reader passes $\mu$ without a write or gate, $-1-e$ must be
a bit. The next zero and the following $-1$ then force a write at
$t+1$ or $t+2$. Either write raises the one at $t+20$ to two. No negative
digit remains before it, so there is no gate. Further writes can only
increase the intervening digits. The reader cannot pass the two.
Thus the marker forces a write at $t$ if it is zero and a gate if it is one.
In the latter case the actual tail after the gate is
$Y-K(\delta+z_*)$ by~\eqref{ctl:eq-exact}. The parsing lemma gives
either $z_*=1-a$ or a reflection with $v_p(z_*)\ge1$ and a strictly
shorter witness for $\varphi(z_*)$. In the reflection case $e=0$ by
reduction modulo $p$. This proves (b2).

\paragraph{Inside a frame.}
Let $t<E$. After the compulsory write, or initially if $t=0$, the
first pattern is
$-e,1,\underbrace{0,\ldots,0}_{18},1$. No write is possible there:
each would turn the next one into a two, with no intervening
negative digit at which to take a gate. Thus $-e$ is a bit.

To obtain the frame before its optional writes, subtract those writes from
$B_P$. At each such site the subtraction removes twenty ones and restores the
block of twenty-one zeros. The only other contributions of these writes
within the frame are taps of delay less than $L$. By
Lemmas~\ref{ctl:lem-generic}
and~\ref{ctl:lem-timing} these land only on fields, never on
signal tracks, markers or fields with markers.

All omitted pulses in $\Pi-\Pi_t$ lie at or after $t+L$.
Since $K=1+r^\eta+O(r^J)$ with $J>L$, the two signal tracks in
columns zero and one read
\[
  \begin{array}{c|cc}
    \text{track}\backslash\text{column} &0&1\\ \hline
   0      &-e&-e'\\
   \eta   &1-e&1-e'
  \end{array}
\]
before any optional writes of this frame. Those writes cannot change
the four entries: the delays to the signal tracks exceed $3L$.
The same delay bound protects every other marker and the field immediately
following it. These pairs already agree with the reference plan. Neither
$\iota$ nor $\iota+\eta$ carries a marker, since $1$ is
not a pin. Contributions from the current frame to other fields may have
either sign, but cannot reach the guards. In particular, until the first
misplaced write, all
negative digits away from the boundary occur singly between a zero
and a one. This verifies both sign conditions.

At an optional site the reader may write on the first zero, in
which case the next twenty entries become ones. A write on any
later zero would raise the following one to two. At a field the
reader cannot write on the guard, a zero marker, or a zero field:
it would again raise the next one to two. In each case consider the first
misplaced write and follow the reader only up to the resulting two. No
delayed effect of that write reaches the two or the next four digits, and the
patterns are more than 150 places apart. The increments cannot
create a gate. For instance, writing on the guard of an unmarked
field of value $v$ leaves $0,v+1,2$. A negative $v+1$ is still
preceded by zero and followed by a positive digit. The sign conditions
therefore persist until the first non-bit, which occurs no later than the
two.

It follows that each field must hold a bit when reached. The four
entries of the table force $e=e'=0$, proving (b1). No gate has occurred. At
the next pause, $t+L-4$, every write in the frame has been made at an allowed
site.

\subsection{Recovering one plan}\label{ctl:induction}

\begin{proof}[Proof of Lemma~\ref{lem:control}(b)]
After each frame we restrict the set of possible plans to agree with the
observed writes. Changing the reference plan within this set must preserve
every earlier conclusion.

At each pause $t$ the retained plans have $E\ge t$. At $t=0$
retain all plans. Later we retain either
the short plan alone, or all long plans extending a path from $v_0$
in $\mathcal G$. That path has $t/L$ edges unless it has reached a
final vertex. A completed path specifies just one plan. For an incomplete
path, the records through $t-L$ determine all events through $t-L+300H$, in
particular through $t$. Thus at every positive pause
the retained plans agree about all writes below $t$, about
$\Pi_t$ if $t<E$, and about whether $t=E$. In the last case they
also agree on $\Pi$.

If no retained plan meets the hypotheses at $t$, choose any of them
and stop. A later test would require $\rho_t\in r^L\mathfrak B$, which would
already permit a test at $t$. Otherwise
use a plan meeting them as reference. Section~\ref{ctl:guards} gives
(b2) and ends the proof if $t=E$. For $t<E$ it proves (b1) for
every retained plan subject to this test. Indeed, even at $t=0$ the
two possible values of $\rho_0$ differ only by $1+a$, of order
$J>L$ in $r$. Hence both give the same integers $e,e'$: reduce
modulo $p$, subtract the constant, divide by $r^\iota$ and reduce
again, using $p>400$ and $0<\iota<L$. We now determine which plans agree with
the writes in this frame.

\emph{Trains.} All private fields held bits at the time of reading.
They received only their intended tests, by
Lemma~\ref{ctl:lem-generic}. Test (Q1) pairs the two slots member by
member. Test (Q2) identifies each member of positive index with its
predecessor $J$ digits earlier, or forces its absence if that
predecessor would precede the start. Thus earlier frames determine every
member except the first.

\emph{Edges.} By (Q3) there is at most one edge at $t$. If the
previous edge entered a nonfinal vertex, (Q4) forces an edge leaving
that vertex. Otherwise the only possible edge leaves $v_0$. Its
presence is the bit $\mathsf p_t$.

\emph{Start and end.} In column zero of the challenge and of (Q7)
the start contribution is $\mathsf p_t$: it comes from the first
members prescribed by (Q5). The end forecast $\mathsf e_t$ comes
from earlier frames and agrees with the reference plan. In
particular it vanishes at $t=0$ and throughout a short plan.
No correction meets this column. Thus~\eqref{ctl:eq-challenge}
and (Q7) give
\[
   \mathsf w_t+\mathsf p_t-\mathsf e_t=[t=0],\qquad
   \mathsf p_t+\mathsf e_t\le1 .
\]
At $t=0$ exactly one of $\mathsf w_0,\mathsf p_0$ is one. The first
choice selects the short plan, the second a first edge. At $t>0$
a fresh start would give $\mathsf e_t=0$ and $\mathsf w_t=-1$.
Thus there is no restart and pin zero is used exactly as forecast.

\emph{Other writes.} By (Q5) every first train member is determined by
the edge, or absent if there is no edge. By (Q6) each nonzero pin is
used exactly as forecast by earlier frames. There are no such pins in
frame zero.

If the short plan was selected, retain it alone. Otherwise extend the path by
the observed edge unless the path is complete. Every path in the
trimmed graph from $v_0$ extends to an accepting one. Hence at least
one plan remains, and all remaining plans agree with the actual
writes below $t+L$. The new series $\widehat z$, when needed at
$t+L$, agrees with the old one below degree $t+L$: the discrepancy
at $t$ vanished, the events through $t$ were fixed and the only
possible change at the first pause was the launch term of order
$J$. The coefficients already read are therefore unchanged, as required at
the next pause. Each frame consumes a nonempty part of the finite witness.
The procedure terminates, and the plan chosen at termination has the asserted
properties.
\end{proof}

\section{Recovering the computation}\label{sec:pulses}

The kernel of $R_2$ fixes the initial datum. The launch must take it to the
first register. An increase requires a prediction one beat \emph{beyond} the
end of a segment. We must verify that prediction even though the intervening
reflection erases the plan.

\subsection{The language of plans}

Count gaps in ticks of two frames, so $Z=r^{2L}$. Since $r=q^7$, $Z$ is
positive and divisible at both $p$ and $p_0$. Take $Z<10^{-6}$. Call a gap
\emph{eligible} if it is an address $y_m$ with $m\in\mathcal L$ or
belongs to the progression
\begin{equation}\label{eq:progression}
                    \ell,\ \ell+h,\ \ldots,\ y_\sigma.
\end{equation}
By definition $\ell\equiv y_\sigma\pmod h$. The
penultimate term is $y_0$, so only the last term is an address.
Write $y_*=y_{m_*}$. Every eligible gap has phase 12 modulo 41.

Use the short plan (one beat, no pulse) and a launch plan with $E=200H$. All
other plans begin with a pulse.
Use the exits in Section~\ref{sec:fees} and the rows of
Table~\ref{tab:division}, with these specifications:
\begin{itemize}
\item A first positive pulse of phase 12 leads to a register test.
If the first pulse in phase 12 is negative, a positive pulse must follow
before the test. At gap exactly $y_*$ that first negative may instead
request the finish adjustment one frame later.
\item Each timer pulse ends the segment in a reflection. A dot in
the table does the same; a wait ends it after the specified delay.
Payment continues within the segment: a positive pulse at a gap above
$123\chi+378$, a negative pulse, and a blank wait congruent to 12
modulo 41 ending in a reflection.
\item In the table and at payment require every pulse gap and
delayed wait to exceed $180h$. All plans satisfy the separation and duration
conditions of Section~\ref{sec:control}.
\end{itemize}

A register test reads 100 negative-positive pairs at eligible gaps,
then a further negative pulse, also at an eligible gap $y$.
The 100 pairs allow time for the control to make its predictions: even the
shortest such sequence takes more than $360h$ ticks. The choices after that
negative pulse are:
\begin{description}[font=\normalfont\itshape,leftmargin=1.2em]
\item[Increase.] Predict the next positive pulse at an eligible gap
and end the segment one beat before it.
\item[Stop.] If $y=y_*$, reflect at the negative pulse.
\item[Short division.] If $y$ is an address congruent to 12 modulo
82, wait $b>180h$ with $b\equiv4\bmod82$ and reflect.
\item[Long division.] Read a positive pulse at an address congruent
to 12 modulo 82. Wait $b>180h$ with $b\equiv44\bmod82$ and reflect.
\end{description}
The resulting language is regular. For each gap the automaton need only store
its residues and count up to fixed thresholds, of which only $y_*$ depends on
the input. A prediction one beat ahead requires bounded lookahead. No test
compares two unbounded gaps.

\subsection{Matching the next pulse}

Fix a live datum $z$, a witness $\omega$ and the plan $P$ given by
Lemma~\ref{lem:control}(b). To apply the lemma at a boundary we must verify
its hypotheses at \emph{every} earlier frame, including the odd frames
between ticks. At a gate we must also distinguish a reflection from a finish,
since (b2) allows either regardless of the plan.

\paragraph{The launch.}
At the kernel point the datum is $1+a$. By
Corollary~\ref{ctl:cor-launch} the plan is a launch. All $\rho_s$
before $E$ vanish, and $z_*=-Z^\ell$. This has positive valuation
at $p$, whereas $1-a\equiv 2\pmod p$. Hence (b2) gives a reflection
and a strictly shorter witness.

\paragraph{The next comparison.}
Begin just after a reflection, with $t=0$ and the new datum as remainder, or
just after a matched pulse at time $t<E$. Call $(z,\omega,P,t)$ a
\emph{cursor}. Assume $\rho_s\in r^L\mathfrak B$ at all boundaries
$s<t$. Suppose the remaining data have the form
\begin{equation}\label{eq:head}
     \frac{Z^k v}{B},\quad k>0,\qquad
     v=e+Zu,\quad B=1+Zw,\qquad 0<|e|<100 .
\end{equation}
Here $k$ counts ticks, $e\in\Z$, and $v,B$ are integer polynomials
in $Z$ with constants $e,1$ and masses at most 1600 and 3200,
respectively. At a fresh start these data exclude a launch:
\eqref{eq:prices} gives
\[
       \left|\frac{v-eB}{ZB}\right|<4\cdot10^5 ,
\]
so $v/B=e+r^L u_1$ with $u_1$ integral at $p$ and $|u_1|<10^5$
since $|r|^L<1/4$.
Thus the second condition of Corollary~\ref{ctl:cor-launch} holds. In both
cases the remainder is $\rho_t$.

The pulse is due at $T=t+2kL$. At a frame boundary $s$ from $t$
up to but not including $T$, before any new prediction, the data
are
\[
               r^{T-s}v/B\in r^L\mathfrak B
\]
since $T-s\ge L$ and $|v/B|<2000$. If the plan predicts a pulse
before $T$ at an internal boundary, subtracting it gives constant
$\pm1$, contrary to (b1). At $T$ itself, if $T<E$, let $d$ be the
prediction, zero if absent. Then
\[
           \rho_T=e-d+r^{2L}\frac{v-eB}{ZB}.
\]
Part (b1) forces $d=e$. The cursor advances to $T$ with the same plan and witness.

\paragraph{A gate at or before the pulse.}
For a short or ordinary plan the same comparison at $E\le T$ gives
$z_*$, except that anticipation subtracts a further $Z^h$. This changes
neither the constant term nor the tail bound, so (b2) applies. We exclude
$z_*=1-a$. Indeed $z_*=A/B$ where
\[
       A=Z^{(T-E)/(2L)}v-dB-\epsilon Z^hB,
       \qquad \epsilon\in\{0,1\},
\]
and $d$ is the prediction at $E$. Both $A$ and $B$ are polynomials
in $Z$. In contrast,
\[
       1-a=2+\frac{x}{1+x^2},\qquad x=r^J,\qquad J=J_0L+\iota .
\]
Since $2L\nmid J$, the polynomial
$(A-2B)(1+x^2)-xB$ in $r$ has coefficient $-1$ at degree $J$.
By~\eqref{eq:head} its mass is at most $10^5<p$. If it vanished, division by
the lowest power of $r$ present and reduction modulo $p$ would give a
contradiction. Thus (b2) forces the constant terms to match and the gate to
reflect. In particular a
delayed reflection without a pulse at $E$ must precede $T$ strictly.

A finish plan ends one frame after its last negative pulse. Once
that pulse matches, its remainder is $(v-eB)/B$.
Dividing by $r^L$ still leaves an element of $r^L\mathfrak B$.
The adjustment adds $1-a$ and the resulting constant is two.
Part (b2) now permits only a finish, and only if the remainder
was exactly zero.

\paragraph{After a reflection.}
The datum zero is not live. Otherwise choose a shortest witness.
A launch is excluded by Corollary~\ref{ctl:cor-launch}. A short plan
returns $\varphi(0)=0$ with a shorter witness. Every other plan
predicts a first pulse at or before $E$. All earlier remainders
vanish. At an internal boundary the prediction gives constant
$\pm1$, contrary to (b1). At $E$ it gives $z_*\equiv\pm1\pmod p$,
neither $0$ nor $1-a$ modulo $p$, contrary to (b2).

On data~\eqref{eq:head} a short plan can remove one beat only when
$k>h$. Each such plan shortens the witness, so a burst must end.
The first pulse after the burst has gap $f\ge\ell$, the original phase modulo
41 and coefficient $se$ as in~\eqref{eq:burst}. The
bounds here are uniform in the number of short plans: starting
with masses at most 800, the cleared formula~\eqref{eq:burst} gives
\eqref{eq:head} at each intermediate reflection. After a pulse the
estimate on $v-eB$ alone does not preserve the mass bounds. For registers
and timers we recover them from the explicit numerators and denominators
in Section~\ref{sec:fees}; in a division we renew them at each application
of the observation rule.

Nor can the remainder vanish at an internal pulse of an ordinary plan. Any
further prediction up to and including $E$
would give the same contradiction as for the datum zero. Without
one the gate would reflect either $0$ or, in case of anticipation,
$-Z^h$. The latter gives $Q_h$, whose gap $h$ is too short.

\subsection{From pulses to a path}

By the extra-beat test of Section~\ref{sec:fees}, the positive
pulse after the launch leaves $-Q_\ell$ at the
first register test. At $-Q_y$ all tested gaps must equal $y$.
After the final negative pulse the data are $Q_y$.

\paragraph{Increase.}
Let $b$ be the time from that negative pulse to the proposed end
of the segment. The actual next pulse has gap $y$. If $b\ge y$, the pulse
falls at or before the gate, contradicting the prediction. Otherwise the
argument of the
reflection is
\[
                       \frac{Z^{y-b}}{1+Z^y}-Z^h .
\]
If $y-b\ne h$, the two leading terms do not cancel. Reflection then leaves a
gap of at most $h<\ell$, which is impossible. For $y-b=h$ the pair
is $(-Z^{y+h},1+Z^y)$, exactly the input to the increase calculation
of Section~\ref{sec:fees}. Exactly one extra reflection succeeds. The first
negative pulse leaves $Q_{y+h}\ne0$ and so cannot end the computation. The
next register test starts at $-Q_{y+h}$. On the initial progression there is
no division or stop
before $y_\sigma$. Beyond it an increase adds $\sigma$ to $m$.

\paragraph{Division.}
The short and long choices leave $Q_y$ and $-Q_y$, respectively,
before the delayed reflection. The wait $b$ must be less than $y$.
The remaining gap $a_0=y-b$ has residue 8 or 50 modulo 82 as in
\eqref{eq:entry}. Neither phase is reserved, so success demands
$a_0>180h$.

To apply Lemma~\ref{lem:division} we must allow returns to the register at
gaps smaller than $4h$.
Fix a bound on witness length. At a position inside a row, including
payment, let success on $(A,B)$ mean that $B\ne0$,
$B\equiv1\bmod Z$ at $p_0$, and there is a cursor at that position with data
$A/B$ whose witness has length at most the fixed bound. At a reflection, instead of a cursor,
require a live datum $\varphi(A/B)$ with a witness within the bound.

The observation rule tests $v,B$ of Laurent mass at most 800,
with $v\equiv e\bmod Z$ and $B\equiv1\bmod Z$ at $p_0$.
By the argument preceding~\eqref{eq:prices} these are polynomials with
constants $e,1$. Thus the division calculation uses only the fixed prime
$p_0$, although the reader tests digits at the larger prime $p$.
Formula~\eqref{eq:head} now forces the next
ordinary pulse. A delayed reflection must precede it strictly.
At every wait or reflection tested by the rule, the remaining gap has residue
other than 12 modulo 41. The burst must therefore lead to a table pulse or a
timer pulse. The final gap exceeds $180h$ in the first case and $200h$ in the
second. This gives the lower bounds on both sides of the wait. At payment the
first gap exceeds $123\chi+378$. In every case the denominator still has
constant one after the indicated operation, including the common
scaling by $1+Z^h$ in~\eqref{eq:burst}. Thus the observation rule holds
without a lower bound of $4h$ at a register exit.

Lemma~\ref{lem:division} gives a payment cursor on $Q_{a_0}$ with
$a_0=jb$. By Section~\ref{sec:fees} the timer forces
$t=a_0-f_j=y_n$ with $n>2\chi$, hence beyond the initial progression.
The next register test forces $n\in\mathcal L$. This is
precisely~\eqref{eq:drop}.

\paragraph{Stop.}
We can request a stop only at $y_*$. The reflection sends $Q_{y_*}$
to $-Z^{y_*}$. The negative pulse at this gap leaves zero and the
finish adjustment gives the exact terminal value. The only other possible
finish is at a first negative pulse of phase 12. The initial and timer loads
give positive first pulses. We excluded an early finish for an increase
above. For a division, Lemma~\ref{lem:division} already allows every reserved
exit, including an immediate stop.

\begin{proof}[Conclusion of Theorem~\ref{thm:spatial}]
At each register test we induct on the length of the witnessing word.
A stop request proves that the target has been reached. An increase
or division produces a new test on a legal successor. For a division, bound
the success predicate by the length of the suffix \emph{after} the first
reflection. The payment witness need not be this suffix, but it is no longer
than the suffix and hence strictly shorter than the original word. Thus the
launch forces the initial progression up to $y_\sigma$, and the subsequent
tests give a finite path from $\sigma$ to $m_*$.

Conversely, given a path, use the launch, the increases along
\eqref{eq:progression}, then the runs of Section~\ref{sec:distance}
for its moves. Every delayed wait and pulse gap in a division has
the strengthened lower bound. Use one short plan for the extra
reflection of each increase. At the target request the stop and use
the finish plan. The 100 pairs ensure the required duration of any segment
containing a register test. Every other long segment apart from the launch
contains a timer gap, a table gap or the final gap $y_*$.
Each intended reflection has argument of positive valuation, and
the last gate is a finish. Apply Lemma~\ref{lem:control}(a) backwards from
the finish. It follows that the kernel datum $1+a$ is live.
Thus a product carries the image of $R_2$ to its kernel.
Lemma~\ref{lem:returns} gives a nonempty zero product. The order of choices
below makes the reduction effective.
\end{proof}

\subsection{Order of choices}\label{sec:choices}

First compute the target of Lemma~\ref{lem:length} and construct the finite
automaton for the plans. The frame
counts, the control graph, the slots and their offsets are determined
before choosing the radix. Scaling the offsets gives integer positions
and fixes the rational functions $\Sigma,Y,K,a$ of $r$. All digit
bounds used in Lemma~\ref{lem:parse} are now fixed.

For a real Taylor estimate factor out the leading power and
normalize the denominator to have constant one. On the unit disk
the numerator is bounded by its coefficient mass. Once the sum of the
absolute values of the nonconstant terms of the denominator is below $1/2$,
its reciprocal has absolute value at most two. This gives effective
bounds also for the unknown tail in a five-digit comparison.

In Section~\ref{sec:parsing} first allow the full digit bound
$D_{\max}$ and list the possible coefficients through degree 36.
At each step bound the next exponent by the absolute eighth
coefficient plus five, using the equality to be lifted. Include
the ninth-coefficient test and the two preimage calculations.
The resulting lists are finite and independent of $p$.
Choose $N_0$ large enough for the resulting real inequalities,
including the initial inequalities of the recurrence,
$|r|\le1/2$ and $|r|^L<1/4$. Choose a prime $p\ne p_0$ exceeding $10^5$,
$2D_{\max}+6$, all denominators and all cleared coefficient
differences in the comparisons. At a step where the exponent has
not yet been lifted, use the larger bound $6(N_0+1)^8$ for it.
Finally clear denominators in $T$ and $IO$. No step requires a bound on the
length of a successful computation.

\appendix

\section{Encoding a computation in one length}\label{sec:source}

To prove Lemma~\ref{lem:length}, follow its edges \emph{backwards} from the
length encoding the input to $\sigma$. Except for the notation of the lemma,
the symbols in this appendix are local.
Translation now subtracts $\sigma$. The two fractions will multiply
part of the length by $3/2$ and $4/3$. If that part is $2^a3^b$,
we have the following two operations:
\[
\begin{array}{c|cc}
 &a&b\\ \hline
 U& a-1&b+1\\
 V& a+2&b-1
\end{array}
\qquad (a,b\ge0\text{ before and after}).
\]
We must prescribe the order of these transfers using only the residue of the
current length modulo a fixed integer.

\subsection{Two balances}

Use the fixed two-counter machine $U_2$ of Ivanov~\cite{Ivanov} in
the form of~\cite{Q}. It starts at label 1 with counters $(i,0)$
and halts at label 278. Its instructions increment a counter or branch
on zero, decrementing in the nonzero branch. We use the halting
reduction specified in Appendix~\ref{sec:verification}.

Give a finite control two nonnegative balances $x,w$ and a zero test on each.
Its two strokes are
\[
 L:(x,w)\mapsto(x-1,w+3),\qquad
 R:(x,w)\mapsto(x+5,w-1).
\]
A negative balance is forbidden. At a machine label represent the
counters $u,v$ after $s$ steps by
\[
               (x,w)=(14C,0),\qquad C=2^u3^v55^s .
\]
In this appendix words are written in execution order. The factor 14 comes
from the detour $RL^5$, which restores the left balance and adds
$5\cdot3-1=14$ to the right. In the group
\[
                    L(RL^5)^e L^{14q-1}
\]
the initial $L$ supplies enough on the right for the first detour.
The group consumes $14q$ on the left and adds $14(3q+e)$ on the right. It is
feasible precisely when the initial left balance is at least $14q$.

Repeat whole groups until the left balance is zero. Then apply $R$
until the right balance is zero. A complete pass is possible exactly
when $q\mid C$ and replaces $C$ by $5(3q+e)C/q$.
\[
\begin{array}{c|ccccc}
\text{operation}& u{+}{+}&v{+}{+}&u{-}{-}&v{-}{-}&\text{zero branch}\\
\hline
(q,e)&(1,19)&(1,30)&(2,5)&(3,2)&(1,8)\\
\text{multiplier}&55\cdot2&55\cdot3&55/2&55/3&55
\end{array}
\]
In a zero branch count the groups modulo 2 or 3, as appropriate, and
permit the turn only for a nonzero remainder. Since $55$ is coprime to six,
$u=0$ precisely when $C$ is odd, and $v=0$ precisely when $3\nmid C$. For
instance, when $u=0$ a decrement cannot exhaust $C$ in pairs, whereas the
zero branch consumes it in units and verifies that the count is odd.

We obtain a finite directed graph whose vertices prescribe strokes.
An edge can require an empty balance \emph{after} the stroke.
A positive-balance test is unnecessary: the next stroke cannot spend from an
empty balance. A label vertex
executes the first $L$, common to all its branches. Within a group the
control stores the destination label, branch, required remainder and
position. A turn vertex executes $R$ and either loops or enters the
destination.
The halt vertex executes a final $L$, which is legal since $x=14C\ge14$.
Number the vertices by positive integers below $326975$, giving
label $s$ the number $s+1$. Indeed, use codes $300+s$ for turns and
$600+s+280(b+6l)$ for the other vertices, where $b=0,\ldots,5$
indexes the branches (distinguishing the two zero tests), and $l$
packs the remainder and position. The product of the remainder
modulus and the number $14q+6e$ of strokes in a group is at most 194.

\subsection{Encoding the control by the order of transfers}

Give $U,V$ a second action, on a residue $z$ modulo $\sigma$:
\[
                U(z)=\tfrac32 z,\qquad V(z)=\tfrac43 z+1 .
\]
Here $\sigma$ is coprime to six. In either order, one $U$ and one $V$
change $(a,b)$ by $(1,0)$. But $UV$ sends $z$ to $2z+1$ and
$VU$ sends it to $2z+3/2$. Thus interchanging the letters writes a bit
without changing the transfer. For $m$ pairs the difference from the all-$UV$
choice is half the binary integer with a one at each $VU$ and a zero at each
$UV$, most significant bit first.

Put $J=120$. With each $P$ independently chosen to be $UV$ or $VU$,
consider two words of length 840:
\begin{equation}\label{eq:twoforms}
 \begin{array}{c|l|c}
     &\text{word}&(\Delta a,\Delta b)\\\hline
  L & U P^{2J-1}V U^{3J} & J(-1,3)\\
  R & V P^{3J-1}U V^J    & J(5,-1)
 \end{array}
\end{equation}
The first can run from $(J,0)$: after $U$ both coordinates are
positive, the pairs add $2J-1$ twos and the next $V$ brings the
number of twos to $3J$. The second runs from $(0,J)$ by the same
count: after $V$ and the pairs there are $3J+1$ twos and $J-1$
threes, and the next $U$ supplies the missing factor of three. Increasing either
initial coordinate preserves feasibility. The net changes give the
converse lower bounds on the coordinate spent.

Take $\sigma=MTIK$ with pairwise coprime factors
\[
       M=8796093022193,\quad T=724687,\quad
       I=326975,\quad K=333853 .
\]
Call the residue modulo $M$ the phase. The other three residues are
a clock and two vertex numbers. Each word starts and ends at phase
$R_0=87654321$. Each word has three versions. All advance the clock by one.
One leaves both vertex numbers unchanged; the others increment the first or
the second. The slopes modulo $TIK$ are one,
since $27^J\equiv2^J$ and $32^J\equiv3^J$ there. The binary choices realize
every translation modulo $\sigma$, since $1/2$ and the suffix multiplier are
units and $2^{2J-1}>\sigma$.
It remains to exclude splices between words.

\paragraph{The phase test.}
The last column encodes the choices in~\eqref{eq:twoforms}. Concatenate the
two hexadecimal strings in each entry and pad the binary expansion on the
left to $239$ bits for $L$ or $359$ for $R$. Read from the most significant
end, with $0$ for $UV$ and $1$ for $VU$.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ccrl@{}}
\toprule
Stroke&Increment&Fourth phase&Switches\\
\midrule
$L$&--&394444446&\texttt{3447a9465f121f7f16dbf4208135}\\
&&&\texttt{3add103a09642045eb59b4e657029}\\
\addlinespace[3pt]
$L$&first&2932381624684&\texttt{290a223b0f7f93b9236c7cd40db933}\\
&&&\texttt{1874801dbecde3fe46da65ff116721}\\
\addlinespace[3pt]
$L$&second&350617287&\texttt{78db9653c6ac107449d26bd2a39311}\\
&&&\texttt{d0c92047140b5a76b0f1f6cd2d788e}\\
\addlinespace[3pt]
$R$&--&311659813&\texttt{2685f4d408d284406b0bcda642da67b44f85f8988da42}\\
&&&\texttt{5e0eb97216076b4ef0e60d23393ac92daa7c33f19b981}\\
\addlinespace[3pt]
$R$&first&5864373674609&\texttt{73f0e78772b4694d3b823b66d8a441fa4401a0d85fd6c}\\
&&&\texttt{9fe64dad6414af1faf59451ed5fcf7e501d0b59e15863}\\
\addlinespace[3pt]
$R$&second&6597420383934&\texttt{5d56532b3d1003441dfc6808f7edbc97211dabc8dc310}\\
&&&\texttt{7c674e535b94c779dc3f3876c364d520b09915538c430}\\
\bottomrule
\end{tabular}
\end{center}

Let $F$ be the set of phases visited along the six words from
$R_0$, including the endpoints. Iterating the two affine maps gives
$|F|=4055$ and verifies the following assertions.
\begin{enumerate}
\item Each word returns to $R_0$ only at the end. The six phases in
the table occur only at the indicated fourth letters. The other
residues have the stated increments (test the two inputs 0 and 1).
\item Of the 16 four-letter words, exactly the six listed beginnings
stay in $F$. No nonempty shorter prefix staying in $F$ returns to
$R_0$.
\item At each prefix of length $4,\ldots,839$ of each listed word,
the alternative next letter goes outside $F$.
\end{enumerate}
Thus any path confined to $F$ from $R_0$ back to $R_0$ is a
concatenation of the six words. The fourth phase identifies the word. Since
both letter actions are invertible modulo $\sigma$, it also suffices to know
the residues there to recover their initial values.

\subsection{One stroke per clock revolution}

At phase $R_0$ and clock zero require an edge from the first vertex to the
second, subject to the balance test of that edge. The first vertex has just
executed its stroke; the second is to execute next. Allow also $(0,2)$ at the
start and $(279,0)$ at the finish, where $0$ denotes no vertex.

For clock readings below $360000$ the second vertex prescribes the stroke and
only the first number may increase. At $360000$ require equality. From that
reading onwards the first vertex prescribes the stroke and only the second
number may increase. Test the choice of word at its fourth letter, using the
clock reading at the start of the word. Each interval is longer than both $I$
and $K$, so the changing number can attain any value. The first interval
copies the current vertex and the second selects its successor. The
prescribed stroke is the same throughout the $T$ words.

At clock zero let $(a,b)=JT(x,w)$. By~\eqref{eq:twoforms} one
revolution carries out exactly one stroke. The empty-balance checks
are $a=0$ or $b=0$. At a genuine check of $b=0$, $a$ is even, so we may
impose this additional condition.
At the finish we need not check the last fraction on the data. The first
vertex number can end at 279 only if it was 279 at the handover. It then
agreed with the second number, which had not changed since the start of the
revolution. The machine had therefore already reached the halt vertex.

\subsection{Packing the residue and the exponents}

Write $H_0$ for the residue with phase $R_0$, clock zero and vertex
numbers $(279,0)$. Encode $Y=2^a3^b$ in a length $n$ by
\begin{equation}\label{eq:packing}
     n+B=SY+t,\qquad 0\le t\le300\sigma,\qquad
     z=H_0+2t\pmod{\sigma}.
\end{equation}
The slot $t$ can descend by $\sigma$ without affecting $z$. For
$j=2,3$ respectively take
\[
\begin{aligned}
 C_2&=282067983912595243979024493873802,\\
 C_3&=421584136979875058803620274305266.
\end{aligned}
\]
They satisfy $200j\sigma\le C_j\le210j\sigma$ and
$2C_2\equiv H_0$, $2C_3\equiv H_0+3\pmod{\sigma}$.
Set
\[
           \xi=B+4C_2-3C_3,\qquad \chi=B+3C_2-2C_3 .
\]
In the reverse direction a fraction takes $n$ to $m$, so the length equation becomes
\[
        j(m+B)=(j+1)(n+B)+C_j.
\]
If the new slot is $t'$, we want
\begin{equation}\label{eq:trade}
         jt'=(j+1)t+C_j,\qquad jY'=(j+1)Y .
\end{equation}
By the congruences for $2C_j$, the first equality gives the prescribed action
of $U$ or $V$ on $z$. The second gives its action on the data.

\paragraph{Marking slots.}
Choose distinct primes $q_t>10000\sigma$, one per slot. By the
Chinese remainder theorem choose $B>10000\sigma$ and then
$S>4B+1000\sigma$ with
\[
\begin{array}{lll}
 6\sigma\mid B, & B\equiv t\pmod{q_t}&\text{for every }t,\\
 \sigma\mid S, & S\equiv0\pmod{q_t}&\text{for every }t,\qquad
 S\equiv1\pmod6 .
\end{array}
\]
Thus $q_t\mid n$ in~\eqref{eq:packing}, and $Y\ge1$ gives $n>2\chi$.
To check the constants in Lemma~\ref{lem:length}, use $6\sigma\mid B$,
$2(\chi-\xi)=401\sigma+3$ and
$-196.138<(\xi-B)/\sigma<-196.137$.

\paragraph{The legal lengths $\mathcal L$.}
Include every positive multiple of $\sigma$. Include any other
positive integer $n$ if and only if some slot $0\le t\le300\sigma$
passes all the following tests:
\begin{enumerate}
\item $q_t\mid n$.
\item The phase of $z=H_0+2t\bmod\sigma$ belongs to $F$. The clock
and vertex numbers are checked at $R_0$ and at the six fourth
phases as in the preceding subsection. At all other phases they
are unrestricted.
\item At an inspection slot, that is,
$100\sigma\le t\le110\sigma$ and $t\equiv-1\bmod6$, impose also
the empty-balance test if one is due. For $a=0$ require $2\mid n$;
for $b=0$ require $3\mid n$.
\end{enumerate}
These are tests on $n$ alone, of period $6S$. At an inspection
slot, \eqref{eq:packing} gives $n\equiv Y-1\pmod6$. The first
balance test says $Y$ is odd; the second says $Y\equiv1\bmod3$,
equivalent to $b=0$ and $a$ even.

\paragraph{The input length.}
Choose $t$ in $[200\sigma,201\sigma)$ with phase $R_0$, clock
zero and vertex numbers $(0,2)$. Since $\sigma$ is odd, the slot is unique.
Take $a=JT\cdot14\cdot2^i$ and $b=0$. The
length given by \eqref{eq:packing} is $m_*$. It is computable,
belongs to $\mathcal L$ and is not a multiple of $\sigma$.

\paragraph{Soundness.}
Reverse a path from $\sigma$ to $m_*$. We show that~\eqref{eq:packing}
persists from $m_*$ until the first multiple of $\sigma$.
A legal length not divisible by $\sigma$ has a slot prime $q_{t'}$. Reduce
the equation for the move
modulo this prime. For a descent it gives $t=t'+\sigma$; for a
fraction it gives the first equality in~\eqref{eq:trade}. These are
equalities because both sides are smaller than $q_{t'}$. In particular the
witnessing slot $t'$ is unique.
Substitution and $(j,S)=1$ then force the second equality, including
exact divisibility. A fraction always lands at a slot $t'\ge200\sigma$. Since
$t'\le300\sigma$, its starting slot satisfies $t\le100\sigma$. The
intervening descents cannot miss an inspection,
since $\sigma\equiv1\pmod{12}$.

A descent cannot be the first move onto a multiple of $\sigma$.
For a fraction landing there we may compute the residue directly as
$H_0+2(m+B)\equiv H_0\bmod\sigma$, without a slot prime.
Indeed $\sigma\mid S,B$, and the length equation still gives the
prescribed affine action on this residue. The preceding phase
cannot be $R_0$, since neither single letter returns to $R_0$.
Thus no balance test is due at that last step. The argument at the
end of the previous subsection certifies halting without using the
last division on $Y$.

\paragraph{Completeness.}
Start at $m_*$. From a high slot descend until $t<12\sigma$ and
$12\mid n+\chi$. This is possible because $\sigma\equiv1\bmod12$.
For the prescribed fraction $j\mid Y$; also
$C_j\equiv(j+1)(\chi-B)\pmod j$, so the new slot in~\eqref{eq:trade}
is integral. It lies between $200\sigma$ and $300\sigma$.
The construction satisfies both the balance tests and the required
$2j\mid n+\chi$. On reaching $H_0$ the length is a multiple of
$\sigma$ and can descend to $\sigma$. Reversing the path proves
Lemma~\ref{lem:length}.

\section{Proofs in Lean}\label{sec:verification}

At revision
\href{https://github.com/forever-and-ever/math/tree/c19d50e861d1edb638070f77beffab5ca4d7888e}{\texttt{c19d50e}}
of~\cite{Lean}, Lean checks the source reduction, the return identities,
the parser and the pulse arithmetic. The proof here gives the finite
control (Section~\ref{sec:control}), its connection with the local
observations and the effective assembly of the matrices on paper.

A later
\href{https://github.com/forever-and-ever/math/blob/23700be729f142f50c49dc3646d27587ae9292c4/planar/Planar/RelayMortality.lean}{end-to-end Lean proof}
establishes undecidability with the rank promises on $T$ and $B$;
the additional promise on $BT^2B$ follows here from
Proposition~\ref{par:prop-hinge}.

\paragraph{Source of undecidability.}
We use the
\href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/SourceMachine/U2Table.lean}{table
of $U_2$}
in the Lean development of~\cite{Q}. Given a program, the reduction in
\href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/SourceMachine/LeanWangMortality.lean}{\code{LeanWangMortality}}
computes an index $i$ such that the program halts on input zero if and only
if the matrix family at $i$ is mortal. Their theorem
\href{https://github.com/j49liu/matrix_mortality_lean/blob/aada88d44685f75d360fd2ca273563d97ab354d2/Mortality/Main.lean}{\code{mortalityFamily\_iff\_u2Halts}}
identifies mortality at $i$ with halting of $U_2$ on counters $(i,0)$.
In turn, \planar{Carry}{Scale.exact\_input} identifies halting with
a path \emph{from} the input length to $\sigma$ in a graph of the
form given in Appendix~\ref{sec:source}. Both endpoints are legal.
Reversing the path gives Lemma~\ref{lem:length}.

\paragraph{Division.}
The certificate for Lemma~\ref{lem:division} is checked in
\planar{Tickets}{Tickets}. The phase test uses three residue tables
containing the set $F$ of Appendix~\ref{sec:source}; even this larger
set of permitted phases forces the six words.

\paragraph{The three-dimensional pair.}
\lean{MatrixMortality/ReturnHinge}{ReturnHinge} gives the rank and
return identities. The uniform estimates are used in
\lean{MatrixMortality/ReturnMachine}{ReturnMachine}.
\lean{MatrixMortality/ReturnRealize}{Reader.read\_iff} proves the
five-digit criterion in both directions, with a positive-valuation
parameter for a reflection. The finite prefix and preimage tests
are in \lean{MatrixMortality/ReturnSpelling}{ReturnSpelling};
\lean{MatrixMortality/ReturnParser}{Reader.parse} gives strict
decrease of path length. For Lemma~\ref{lem:parse}(a) the word identities
suffice without a window assumption.
\lean{MatrixMortality/HeptagonalRelay}{HeptagonalRelay} verifies the
six polynomial identities for the pulse predictions and their
coefficient bounds. For the arithmetic,
\planar{RelayRead}{Lens.halts} proves soundness assuming the local
observations in \planar{RelayLook}{RelayLook};
\planar{RelaySing}{score} proves the equivalence with halting for
the exact pulse rules. The formal argument charges each negative
pulse in a register test against a finite budget. In
Section~\ref{sec:pulses} we instead charge the reflection between
successive tests. 

\paragraph{Reproduction.}
At revision \texttt{c19d50e} run \code{scripts/check.sh proofs planar}
from the repository root. The main development pins Lean 4.33.1;
the planar development uses Lean 4.31.0 and the revision of the
companion project in~\cite{Q}. For the pulse arithmetic use
\code{scripts/check-planar.sh frontier}.
The scripts compare transitive axiom dependencies with the recorded lists.
The only axioms used are propositional
extensionality, classical choice and soundness of quotient types.

\paragraph{Provenance.}
Astra 6.3, elicited by Evgeny Naumov, discovered the
proof of Theorem~\ref{thm:spatial}. This article revises the
three-dimensional argument in~\cite{Combined},
written and revised by Astra 6.3, Claude Fable 5.2 and Gemini 4 Neon.

\end{document}